\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[hmargin=0.95in,vmargin=0.85in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\bv}{\mathbf{e}}            
\newcommand{\Lis}{\mathcal{L}}          
\newcommand{\rect}[2]{[#1,#2]}
\newcommand{\Digits}{\mathcal{S}}       
\newcommand{\Rel}{\mathcal{N}}          
\newcommand{\Pairs}{\mathcal{P}}        
\newcommand{\marg}{\mathcal{A}}         
\newcommand{\inc}{\mathcal{C}}          
\newcommand{\hyp}{\mathcal{K}}          
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\hc}[1]{\textup{(#1)}}      
\DeclareMathOperator{\ev}{ev}

\newcommand{\leanstatus}{ Theorems~\ref{thm:geometries} and~\ref{thm:zerosum}, Corollary~\ref{cor:even} and the statement on prescribed lines in Section~\ref{ss:zerosum} have also been proved formally in the proof assistant Lean~4 with its library Mathlib, and so has the value $2^{2d}+2$ of the chromatic index of $\PG(2d,2)$ for large~$d$. The upper bound for the number of resolutions of an arbitrary Steiner triple system (Section~\ref{ss:upper}) has been proved formally too, with the error term $O(N^{-1/4})$ instead of $O(N^{-1/3})$. The formal proof of the theorems has the same steps as Sections~\ref{sec:criterion} to~\ref{sec:zerosum}, but it treats only zero-sum systems; it contains a proof of the proposition quoted from \cite{V}. Not formalized are the general criterion, Theorem~\ref{thm:criterion}, the results on Steiner triple systems under a spectral condition, that is Theorem~\ref{thm:steiner} and Corollary~\ref{cor:netto}, and the remarks in Section~\ref{sec:remarks}. The formal statements are in the file \path{Challenge.lean} in the folder \path{abelian-resolutions/lean} of the repository.}
\newcommand{\programsplace}{The programs and their results are in the repository \url{https://github.com/emmavine/asymptotic-combinatorics}, in the folder \path{abelian-resolutions/article/program}.}

\pdftrailerid{}
\hypersetup{pdftitle={Counting resolutions of projective and affine geometries, and of triple systems with an abelian quotient},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Counting resolutions of geometries and triple systems]{Counting resolutions\\ of projective and affine geometries,\\ and of triple systems with an abelian quotient}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A resolution of a set of lines is a partition of it into classes such that each point lies on exactly one line of each class. We show that the lines of the projective space $\mathrm{PG}(2d-1,2)$, and the lines of the affine space $\mathrm{AG}(d,3)$, have $((1+o(1))N/(2\e^3))^{N(N-1)/6}$ resolutions, where $N$ is the number of points. This is the largest possible value for a Steiner triple system with $N$ points, up to the term $o(1)$. More generally, we count the partitions of the zero-sum triples of an abelian group, which has few elements of order two or is a vector space over the field with two elements, into classes with a bounded number of prescribed missing points; for large order, the only obstructions are the number of points and the sum of the points in each class. For the projective spaces of even dimension over the field with two elements this gives the number of optimal colourings of the lines, whose number of colours was determined by Meszka. The proof gives a general criterion for dense linear hypergraphs which have an abelian quotient. We verify it for Steiner triple systems with equidistributed labels under a spectral condition, and we give an infinite family of such systems which are not geometries. The results on the geometries and on zero-sum triples have been formally verified in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Two geometries}\label{ss:geometries}
A \emph{resolution} of a set of lines, or of any family of subsets of a finite set of points, is a partition of the family into classes, such that in each class every point is contained in exactly one member. For the lines of a projective space a resolution is also called a \emph{parallelism}.

The projective space $\PG(2d-1,2)$ has the $N=2^{2d}-1$ non-zero vectors of $\F_2^{2d}$ as points, and its lines are the triples $\{x,y,z\}$ of points with $x+y+z=0$. The affine space $\AG(d,3)$ has the $N=3^d$ vectors of $\F_3^d$ as points, and its lines are the triples of different points with $x+y+z=0$. In both cases two points lie on exactly one line, so there are $\frac{N(N-1)}6$ lines, and a resolution has $\frac{N-1}2$ classes with $\frac N3$ lines each. It is well known that there are resolutions: in $\AG(d,3)$ one can take the classes of parallel lines, and for $\PG(2d-1,2)$ this follows from results of Zaitsev, Zinoviev and Semakov \cite{ZZS} and, independently, of Baker \cite{Baker}. We count all of them.

\begin{maintheorem}\label{thm:geometries}
There is an absolute constant $c>0$ such that for large $d$ the number of resolutions of $\PG(2d-1,2)$, and also of $\AG(d,3)$, is
\[
 \exp\Bigl(\frac{N(N-1)}6\bigl(\log\tfrac N2-3+O(N^{-c})\bigr)\Bigr),
\]
where $N$ is the number of points.
\end{maintheorem}

In other words, the number is $((1+o(1))\frac N{2\e^3})^{N(N-1)/6}$. Every system of triples such that two points lie in exactly one triple has at most so many resolutions (Section~\ref{ss:upper}). So the two geometries have almost as many resolutions as possible, although they are very special. The smallest cases are $\PG(3,2)$, with $56$ partitions of the points into lines and $240$ resolutions, and $\AG(2,3)$, with a single resolution. The theorem says nothing about such small cases: see Section~\ref{ss:limits}.

\subsection{Triples with sum zero}\label{ss:zerosum}
Both geometries are special cases of the following situation. Let $W$ be a finite abelian group of order $n$, let $V\subset W$, and let $E$ be a set of triples $\{x,y,z\}\subset V$ of three \emph{different} elements with $x+y+z=0$. For $v\in V$ let $d_E(v)$ be the number of triples in $E$ which contain $v$. We say that $(W,V,E)$ is a \emph{zero-sum system with defect $K$} if
\begin{enumerate}
\item[(a)] $|W\setminus V|\le K$, and $d_E(v)\ge\frac{n-K}2$ for all $v\in V$;
\item[(b)] $W$ has at most $K$ elements $w$ with $2w=0$, or $W=\F_2^m$ for some $m$.
\end{enumerate}
In the second case of (b) we have $0\notin V$, because $0$ is in no triple of different elements with sum $0$. A \emph{matching} is a set of disjoint triples.

\begin{maintheorem}\label{thm:zerosum}
Let $K$ be fixed, let $(W,V,E)$ be a zero-sum system with defect $K$, let $I$ be a finite set of indices, and let $U_i\subset V$ $(i\in I)$ be sets such that
\begin{equation}\label{eq:gaps}
 |U_i|\le K\quad(i\in I),\qquad|\{i\in I:v\in U_i\}|=|I|-d_E(v)\le K\quad(v\in V).
\end{equation}
If $n\ge n_0(K)$, then $E$ can be partitioned into matchings $F_i$ $(i\in I)$ such that $F_i$ covers exactly the points of $V\setminus U_i$, if and only if for all $i\in I$
\begin{equation}\label{eq:balance0}
 3\ \text{ divides }\ |V\setminus U_i|\qquad\text{and}\qquad\sum_{v\in V\setminus U_i}v=0 .
\end{equation}
In this case the number of such families $(F_i)$ is $\exp(|E|(\log\frac n2-3+O_K(n^{-c})))$, where $c>0$ is absolute.
\end{maintheorem}

The conditions \eqref{eq:gaps} are clearly necessary, apart from the bounds $K$, and so is \eqref{eq:balance0}. So there is no other obstruction, if $n$ is large. For small $n$ there are others. For instance, let $E$ be the set of the $12$ lines of $\AG(2,3)$, let $|I|=5$, let $U_1,U_2,U_3$ be three parallel lines, and $U_4=U_5=\varnothing$. Then \eqref{eq:gaps} and \eqref{eq:balance0} hold with $K=3$. But $F_1$ would consist of two disjoint lines which do not meet $U_1$, that is, of $U_2$ and $U_3$, and in the same way $F_2$ would consist of $U_1$ and $U_3$. So $F_1$ and $F_2$ would not be disjoint.

For Theorem~\ref{thm:geometries} take for $E$ the set of all lines and $U_i=\varnothing$; the condition \eqref{eq:balance0} holds because $3$ divides $N$ and the sum of all points is $0$. We can also prescribe a part of the resolution: if $F^0_1,\dots,F^0_{(N-1)/2}$ are disjoint sets of lines, each of which consists of at most $K$ disjoint lines, and if every point lies on at most $K$ lines of their union, then the number of resolutions with classes $F_i\supset F^0_i$ is given by the same formula, for $N\ge N_0(K)$. (Remove the lines of the $F_i^0$ from $E$, and let $U_i$ be the set of the points on the lines of $F_i^0$.)

If the dimension is even, the lines of $\PG(2d,2)$ have no resolution, because the number of points is not divisible by $3$. One can ask for the smallest number of classes of disjoint lines which are necessary, called the \emph{chromatic index}. It was determined by Meszka \cite{Meszka}, see \cite[Theorem~1.2]{XF}: it is $2^{2d}+2$ for all $d\ge2$. For large $d$ we obtain another proof, and the number of optimal colourings.

\begin{maincorollary}\label{cor:even}
Let $N=2^{2d+1}-1$, and let $d$ be large. The number of partitions of the lines of $\PG(2d,2)$ into $2^{2d}+2$ sets of disjoint lines is $\exp(\frac{N(N-1)}6(\log\frac N2-3+O(N^{-c})))$.
\end{maincorollary}

\subsection{A criterion, and Steiner triple systems}\label{ss:steiner}
The proof of Theorem~\ref{thm:zerosum} uses few properties of the group. In Section~\ref{sec:criterion} we state a criterion, Theorem~\ref{thm:criterion}, for linear $k$-uniform hypergraphs whose degrees are proportional to the number of points. It has four hypotheses: one on the degrees, one on the incidence map, one on a labelling of the points by a finite abelian group such that the labels of each edge have the sum zero, and one on the existence of certain exchanges. The conclusion is that there are as many partitions into perfect matchings as possible, if the labels of all points have the sum zero. The group tables in \cite{V} are another example.

As a second application we consider Steiner triple systems. A \emph{Steiner triple system} of order $N$ is a set of triples, called \emph{blocks}, in a set $V$ of $N$ points, such that two points are contained in exactly one block. For $x\ne z$ let $z\circ x$ be the third point of the block which contains $z$ and $x$. Consider the Markov chain on the ordered pairs of different points which goes from $(x,y)$ to
\begin{equation}\label{eq:chain}
 (z\circ y,\ z\circ x),\qquad z\in V\setminus\{x,y\}\text{ uniformly distributed}.
\end{equation}
For group tables such a chain was used by Eberhard, Manners and Mrazovi\'c \cite{EMMq}. Suppose that a map $\phi$ from $V$ to a finite abelian group $H$ satisfies $\phi(x)+\phi(y)+\phi(z)=0$ for all blocks. Then the chain preserves $\phi(x)-\phi(y)$. Let $T$ be its transition operator on functions of the pairs.

\begin{maintheorem}\label{thm:steiner}
Let $\eps>0$ and $K$ be fixed. Consider a Steiner triple system of order $N\equiv3\pmod6$ and $\phi\colon V\to H$ as above. Suppose that there is $b\ge1$ such that each element of $H$ is the label $\phi(v)$ of $b$ points, except for at most $K$ elements of $H$, which are labels of $b-1$ points. Suppose that $T$ has norm at most $1-\eps$ on the orthogonal complement of the functions of $\phi(x)-\phi(y)$. If $N\ge N_0(\eps,K)$, then the system has a resolution if and only if $\sum_{v\in V}\phi(v)=0$, and then the number of resolutions is $\exp(\frac{N(N-1)}6(\log\frac N2-3+O_{\eps,K}(N^{-c})))$, where $c>0$ is absolute.
\end{maintheorem}

For $\PG(2d-1,2)$ and $\AG(d,3)$ the hypothesis holds with $b=1$ and $\phi(v)=v$. Indeed, from $(x,y)$ the chain goes with probability $\frac1{N-2}$ to each pair of different points with the same difference, except for $(y,x)$ in the first case, and for $(-x-y,x)$ and $(y,-x-y)$ in the second one. So on the functions with mean $0$ on the set of these pairs, $T$ is $-\frac1{N-2}$ times the sum of at most two permutations, and its norm is at most $\frac2{N-2}$.

Here is an infinite family with a non-trivial $H$ and large $b$. Let $p\equiv7\pmod{12}$ be a prime. In $\F_p$ there is an element $\omega$ with $\omega^2-\omega+1=0$. The images of $\{0,1,\omega\}$ under the maps $x\mapsto sx+t$, where $s$ is a non-zero square and $t\in\F_p$, form a Steiner triple system on $\F_p$, the \emph{Netto system}. Let $V=\F_p\times\F_3$, with the blocks
\begin{equation}\label{eq:netto}
 \begin{aligned}
 &\{(x,0),(y,1),(z,2)\}&&\text{with }x+y+z=0,\\
 &\{(x,i),(y,i),(z,i)\}&&\text{with }\{x,y,z\}\text{ in the Netto system and }i\in\F_3 .
 \end{aligned}
\end{equation}

\begin{maincorollary}\label{cor:netto}
For large primes $p\equiv7\pmod{12}$, \eqref{eq:netto} is a Steiner triple system of order $N=3p$ with $\exp(\frac{N(N-1)}6(\log\frac N2-3+O(N^{-c})))$ resolutions.
\end{maincorollary}

Here $\phi(x,i)=i$ and $b=p$. The spectral condition follows from Weil's bound for character sums. This system is not a geometry; it is made of three copies of a Steiner triple system and of the addition table of $\F_p$.

\subsection{What was known}\label{ss:known}
\emph{Existence.} The first resolutions of $\PG(2d-1,2)$ come from partitions of the Hamming codes into translates of the Preparata codes. Such partitions were found by Zaitsev, Zinoviev and Semakov \cite{ZZS} and independently by Baker \cite{Baker}; see \cite{HT} for the history, which we follow here, and for more general constructions of this kind. We do not know any earlier estimate for the number of resolutions of $\PG(2d-1,2)$ or $\AG(d,3)$ in the literature. The number of non-isomorphic resolvable Steiner triple systems related to $\AG(d,3)$ is studied in \cite{SXK}; this is a different question, since there the system is not fixed.

\emph{Random systems.} Kwan \cite{Kwan} proved that almost all Steiner triple systems of order $N\equiv3\pmod6$ have a class of disjoint blocks covering all points, and Ferber and Kwan \cite{FK} that almost all blocks can be partitioned into such classes. Bowtell and Montgomery \cite{BM} proved that almost all Latin squares can be partitioned into transversals. A few days before this paper was written, Bao, Chen and Fan \cite{BCF} proved that almost all Steiner triple systems of order $N\equiv3\pmod6$ have a resolution, which was a conjecture of Ferber and Kwan. Three days later, Hou and Zhang \cite{HZ} announced that almost all of them have $((1+o(1))\frac N{2\e^3})^{N^2/6}$ resolutions, which answers a question of Tang and Zhao \cite{TZ}. They deduce this from a criterion for regular uniform hypergraphs \cite[Theorems~2.2 and~2.3]{HZ}. The corresponding upper bound for Latin squares is due to Boyadzhiyska, Das and Szab\'o \cite{BDS}; Dai, Divoux and Kelly \cite{DDK} proved a general upper bound of this kind for the edge-colourings of regular uniform hypergraphs. Keevash \cite{KeevashII} proved the existence of resolvable designs with many parameters by a general method, which does not treat a given system.

\emph{Group tables.} In \cite{V} we proved the analogue of Theorem~\ref{thm:zerosum} for the multiplication tables of all finite groups: there the triples are $(x,y,xy)$, and the points are of three kinds.

\subsection{Method}\label{ss:method}
The architecture of the proof is that of \cite{BM} and \cite{HZ}, and of \cite{V}: we reserve a small random part of the lines and of the places in the classes; we install in the classes small structures which can be modified later; we assign almost all lines by a random greedy procedure and count its outcomes; finally we assign the remaining lines with the help of the reserve, and repair the defects.

The criterion of \cite{HZ} does not apply to the geometries. Its condition (H4) requires for any two points $x\ne y$ of the same kind many exchanges of bounded size between two classes, in which the first class loses $x$ and gains $y$. If the points have labels with sum zero on all lines, such an exchange is possible only if $\phi(x)=\phi(y)$ (Section~\ref{ss:HZ}). In the two geometries there is no such exchange at all. The criterion of Bao, Chen and Fan \cite[Theorem~2]{BCF} does not apply either. It requires that every triple of points, not only the lines, has an \emph{absorber}: two sets of disjoint lines, such that the second one covers a set $W$ of other points and the first one covers $W$ and the triple. If the points have labels with sum zero on all lines, this implies that the labels of the triple have the sum zero. For $\AG(d,3)$ this is observed in \cite{BCF}.

We use exchanges of $O(\log N)$ points at the same time, whose labels have the sum zero. The tools for this come from \cite{V}: sparse lists of such exchanges are fixed in advance and are sufficient to repair every possible family of defects; the labels are decomposed into binary digits, and one treats the carries.

What is new is that there is only one kind of points. In \cite{V} the symbols play a special role: when the last cells are assigned, each class receives each symbol exactly once, and so its size is correct. Here this makes no sense. Our solution makes the last step much simpler: the remaining lines are assigned greedily (Proposition~\ref{prop:closing}), without any theorem of Hall type. The price is that the number of lines in a class may be wrong. We correct it by \emph{moving whole lines} from one class to another, according to a list which is also fixed in advance (Proposition~\ref{prop:moves}).

\subsection{Limits, and how the paper has been checked}\label{ss:limits}
The statements are asymptotic in a strong sense. With the exponents used below, the proofs need for instance that $N^{1.25\cdot10^{-10}}$ is larger than $\log N$, so $N$ must have more than ten billion digits. We have not tried to improve this. There are natural systems which are not covered, for instance the direct powers of a fixed Steiner triple system without labels, and the lines of $\PG(n,3)$; see Section~\ref{sec:remarks}.

The proofs are complete, except that one combinatorial proposition on lists of rectangles (the case $|X|\le|I|$ of Proposition~\ref{prop:rect}) is quoted from \cite{V}. They have not been checked by a human expert; see the declaration at the end.\leanstatus

\section{The criterion}\label{sec:criterion}

\subsection{Hypotheses}\label{ss:hypotheses}
Let $k\ge3$ and $\rho\ge1$, and let $V$ be a set of $N$ \emph{points}, which is the disjoint union of $\rho$ \emph{parts} $V_1,\dots,V_\rho$. Let $E$ be a set of subsets of $V$ with $k$ elements, called \emph{edges}, such that two different edges have at most one common point. Let $k_1,\dots,k_\rho\ge1$ be integers with $k_1+\dots+k_\rho=k$, and suppose that each edge has exactly $k_a$ points in $V_a$, for $a\le\rho$. For a set $Q$ of edges and a point $v$ let $d_Q(v)$ be the number of edges of $Q$ which contain $v$, and let $V(Q)$ be the set of the points contained in the edges of $Q$. A \emph{matching} is a set of disjoint edges.

Let $I$ be a set of $D$ \emph{indices}. For $i\in I$ let $U_i\subset V$ be a set of \emph{gaps}, and let $V^i=V\setminus U_i$. We look for partitions of $E$ into matchings $F_i$ $(i\in I)$ with $V(F_i)=V^i$. The hypotheses contain constants $c_0>0$, $C_0$ and $K$.

\begin{itemize}
\item[\hc E] (Degrees.) $D\ge c_0N$. For all $i\in I$ we have $|U_i|\le K$, and there is an integer $n_i$ with $|V^i\cap V_a|=k_an_i$ for all $a$. For all $v\in V$
\[
 |\{i\in I:v\in V^i\}|=d_E(v)\ge D-K .
\]
\item[\hc I] (Incidence.) Let $\inc\colon\R^E\to\R^V$ be the incidence map, $(\inc w)_v=\sum_{e\ni v}w_e$, and let $\mathcal W$ be the space of all $y\in\R^V$ such that $\frac1{k_a}\sum_{v\in V_a}y_v$ does not depend on $a$. There is a linear map $S\colon\mathcal W\to\R^E$ with $\inc Sy=y$ and $\norm{Sy}\le\frac{C_0}N\norm y$ for all $y\in\mathcal W$. Here and in the sequel, $\norm\cdot$ is the maximum norm.
\item[\hc L] (Labels.) There are a finite abelian group $H$ with $|H|\le N^{C_0}$ and a map $\phi\colon V\to H$ with $\sum_{v\in e}\phi(v)=0$ for all $e\in E$. Let $H_0$ be the subgroup generated by the differences $\phi(x)-\phi(y)$ for $x,y$ in the same part. It is written as a direct sum of cyclic groups, generated by elements $h_j$ of orders $m_j\ge2$. For each of the \emph{digits} $s=2^\nu h_j$, $0\le\nu\le\lfloor\log_2(m_j-1)\rfloor$, there are at least $c_0N$ disjoint ordered pairs $(P^+,P^-)$ of points of $V_1$ with $\phi(P^+)-\phi(P^-)=s$.
\item[\hc X] (Exchanges.) This hypothesis is about $\kappa\le1+2\log_2|H|$ pairs $(x_l,y_l)$ of points such that all $2\kappa$ points are different, $x_l$ and $y_l$ are in the same part for each $l$, all pairs except for at most one are in $V_1$, and
\begin{equation}\label{eq:balanced}
 \sum_{l=1}^\kappa\bigl(\phi(x_l)-\phi(y_l)\bigr)=0 .
\end{equation}
Let $e_l\ni x_l$ and $f_l\ni y_l$ be edges, the \emph{initial edges}, such that all $2\kappa$ edges are disjoint. Their points are called \emph{imposed}. Then there is a probability distribution on the pairs $(\mathcal O,\mathcal I)$ of disjoint subsets of $E$ such that, with $\ell=(\log N)^{C_0}$:
\begin{enumerate}
\item[(a)] Always, $\{e_1,\dots,e_\kappa\}\cup\mathcal I$ and $\{f_1,\dots,f_\kappa\}\cup\mathcal O$ are matchings. The first one covers $x_1,\dots,x_\kappa$ and none of the $y_l$, the second one covers $y_1,\dots,y_\kappa$ and none of the $x_l$, and every other point is covered by both of them or by none.
\item[(b)] Always, $|\mathcal O|=|\mathcal I|\le\ell$.
\item[(c)] A given point which is not imposed is in an edge of $\mathcal O\cup\mathcal I$ with probability at most $\ell/N$. A given edge belongs to $\mathcal O\cup\mathcal I$ with probability at most $\ell/N$, and with probability at most $\ell/N^2$ if it contains no imposed point.
\end{enumerate}
\end{itemize}

We think of the edges $e_l$ and $\mathcal I$ as belonging to one class, and of the edges $f_l$ and $\mathcal O$ as belonging to another one. If they are exchanged, the first class loses the points $x_l$ and gains the $y_l$, and conversely for the second class.

\begin{theorem}\label{thm:criterion}
Suppose that \hc E, \hc I, \hc L and \hc X hold, and that $N\ge N_0(k,\rho,c_0,C_0,K)$. Then $E$ can be partitioned into matchings $F_i$ $(i\in I)$ with $V(F_i)=V^i$ if and only if
\begin{equation}\label{eq:balance}
 \sum_{v\in V^i}\phi(v)=0\qquad\text{for all }i\in I.
\end{equation}
In this case the number of such families $(F_i)$ is $\exp(|E|(\log D-k+O(N^{-c})))$, where $c>0$ depends only on $k$.
\end{theorem}

The condition \eqref{eq:balance} is necessary: sum $\phi$ over the points of the edges of $F_i$. The theorem is proved in Sections~\ref{ss:upper} to~\ref{sec:proof}. The hypotheses are verified for zero-sum systems in Section~\ref{sec:zerosum} and for Steiner triple systems in Section~\ref{sec:steiner}.

\subsection{Conventions}\label{ss:conventions}
From now on we are in this situation. The letters $c$, $C$ denote positive constants which may change from line to line. They depend on $k,\rho,c_0,C_0$, and not on $K$ unless this is indicated. The number $K$ is fixed and $N$ is large. We use Chernoff's inequality, and Hoeffding's inequality $\PP(|X-\E X|\ge\lambda)\le2\exp(-2\lambda^2/n)$ for a sum $X$ of $n$ independent indicators. ``With high probability'' means with probability $1-o(1)$.

By \hc E we have $D\le d_E(v)+K\le\frac{N-1}{k-1}+K\le N$, and
\begin{equation}\label{eq:sizeE}
 |E|=\sum_{i\in I}n_i=\frac{DN}k\Bigl(1+O\bigl(\tfrac KN\bigr)\Bigr).
\end{equation}
Moreover $|V_a|=k_an_i+O(K)\ge cN$. A pair $(i,v)$ is \emph{admissible} if $v\in V^i$. For given $i$, and also for given $v$, at most $K$ pairs are not admissible. The parameters are
\begin{equation}\label{eq:parameters}
 t=N^{-a},\quad p=t^{k+1},\quad r=t+p,\quad\beta=t^{8k},\quad q=N^{-a/13},\quad\theta=C_1\sqrt q .
\end{equation}
Here $a>0$ is small, depending only on $k$. The strongest condition comes from the proof of Proposition~\ref{prop:greedy}, where we need that $N^{-1/5}p_*^{-3k}=o(\beta)$ for $p_*=\frac\beta4$; for this it is sufficient that $8k(3k+1)a<\frac15$. For $k=3$ one can take $a=10^{-7}$. The constant $C_1$ is chosen in Section~\ref{ss:resources}; it depends on $k,\rho,c_0,C_0$ only. So $\beta<p<t<q<\theta$, up to constants, and all these numbers are at least $N^{-c'}$ with $c'$ as small as we need.

\subsection{The upper bound}\label{ss:upper}
This is the argument of \cite{BDS}. Suppose that there is a family $(F_i)$, and choose one at random, uniformly. Give to the edges independent priorities, uniform on $[0,1]$, and reveal the indices $i(e)$ of the edges in the order of decreasing priorities. By the chain rule, the entropy of the family is at most the mean of $\sum_e\log N_e$, where $N_e$ is the number of indices $j$ such that no edge of $F_j$ which meets $e$ has been revealed before $e$. Fix the family, and let $u$ be the priority of $e$. If $F_j$ covers the $k$ points of $e$ and $j\ne i(e)$, then $k$ different edges of $F_j$ meet $e$, because another edge does not contain two points of $e$; the probability that none of them has been revealed is $u^k$. Each point is missed by at most $K$ of the $F_j$. So the mean of $N_e$, given $u$, is at most $1+kK+Du^k$. By Jensen's inequality the logarithm of the number of families is at most
\[
 |E|\int_0^1\log\bigl(1+kK+Du^k\bigr)\dif u=|E|\bigl(\log D-k+O_K(N^{-1/k})\bigr).
\]
This proves the upper bound in Theorem~\ref{thm:criterion}. We did not use any hypothesis except \hc E. In particular a Steiner triple system of order $N$ has at most $\exp(\frac{N(N-1)}6(\log\frac N2-3+O(N^{-1/3})))$ resolutions.

\subsection{Plan of the proof of the lower bound}\label{ss:plan}
We assume \eqref{eq:balance}.
\begin{enumerate}
\item We choose random sets: a set $E_0$ of edges, and for each index $i$ two disjoint sets $R_i,T_i\subset V^i$. Whatever happens later, the edges which remain at the end can be assigned to the classes, provided that we may leave some points of $R_i$ uncovered in the class $i$ (Section~\ref{sec:closing}).
\item We put into each class $i$ a small set $P_i$ of edges, which covers the points of $T_i$ twice and avoids $R_i$. The sets $P_i$ can be modified so as to repair all defects which may occur at the end (Sections~\ref{sec:lists} and~\ref{sec:installation}).
\item We assign almost all other edges by a random greedy procedure, which has at least $\exp(|E|(\log D-k-O(N^{-c})))$ outcomes (Section~\ref{sec:counting}).
\item For each outcome, we assign the remaining edges by the first step. Now each point outside $R_i\cup T_i$ is covered once in the class $i$, the points of $T_i$ are covered twice, and some points of $R_i$ are not covered. We modify the sets $P_i$ to repair this (Section~\ref{sec:proof}).
\end{enumerate}

\section{Assigning the last edges}\label{sec:closing}

Make the following random choices, all independent. Each edge of $E$ belongs to $E_0$ with probability $p$; then one of its points, uniformly chosen, is its \emph{designated} point. For each admissible pair $(i,v)$, the point $v$ belongs to $R_i$ with probability $r$, to $T_i$ with probability $t$, and to none of them otherwise. Each element of $R_i$ is put into $R_i^1$ or into $R_i^2$ with probability $\frac12$ each.

\begin{lemma}\label{lem:typical}
With high probability the following statements hold.
\begin{enumerate}
\item[(a)] For each admissible pair $(i,v)$, at least $cpr^{k-1}N$ edges $e\in E_0$ have the designated point $v$ and satisfy $e\setminus\{v\}\subset R_i^1$.
\item[(b)] For each $e\in E$, at least $cr^kN$ indices $i$ satisfy $e\subset R_i^2$.
\item[(c)] For all points $v$, all $i\in I$ and all $a\le\rho$,
\begin{gather*}
 d_{E_0}(v),\ \sum_{i\in I}\bigl(\ind_{\{v\in R_i\}}-\ind_{\{v\in T_i\}}\bigr)=pD+O(\sqrt N\log N),\\
 |R_i\cap V_a|-|T_i\cap V_a|=p|V_a|+O(\sqrt N\log N),\\
 |R_i\cup T_i|,\ |\{i:v\in R_i\cup T_i\}|\le3tN .
\end{gather*}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) At least $d_E(v)-K\ge cN$ edges containing $v$ are subsets of $V^i$, and they are disjoint outside $v$. So the number in question is a sum of independent indicators with mean at least $cN\cdot\frac pk(\frac r2)^{k-1}$. (b) For at least $D-kK$ indices all points of $e$ are admissible; the mean is at least $\frac D2(\frac r2)^k$. In both cases the mean is a power of $N$, and Chernoff's inequality is sufficient for a union over all choices. (c) follows from Hoeffding's inequality, applied to the sums over $R$ and over $T$ separately, since $r-t=p$; the terms $O(K)$ are absorbed.
\end{proof}

\begin{proposition}\label{prop:closing}
Suppose that (a), (b) and (c) hold. Then for \emph{all} sets $\widehat E$ and $\widehat V^i$ $(i\in I)$ with $E_0\subset\widehat E\subset E$ and $R_i\subset\widehat V^i\subset V^i$ such that
\begin{gather}
 |\widehat V^i\setminus R_i|\le\beta N\quad(i\in I),\qquad|\{i:v\in\widehat V^i\setminus R_i\}|\le\beta N\quad(v\in V),\label{eq:excess}\\
 d_{\widehat E}(v)=\sum_{i\in I}\bigl(\ind_{\{v\in\widehat V^i\}}-\ind_{\{v\in T_i\}}\bigr)\quad(v\in V),\label{eq:exact}
\end{gather}
there is a partition of $\widehat E$ into matchings $F_i$ $(i\in I)$ with $\widehat V^i\setminus R_i\subset V(F_i)\subset\widehat V^i$.
\end{proposition}
\begin{proof}
By (c), \eqref{eq:excess} and \eqref{eq:exact} we have $d_{\widehat E}(v)\le2pN$ for all $v$.

\emph{First step.} For each $i$ and each $v\in\widehat V^i\setminus R_i$, one after the other, we assign to $i$ an edge as in (a) which has not been used before, and whose points different from $v$ have not been used before in the class $i$. An edge is used only for its designated point, so by \eqref{eq:excess} at most $\beta N$ of the edges with the designated point $v$ have been used. At most $(k-1)\beta N$ points of $R_i^1$ have been used in the class $i$, and each of them is in at most one edge with $v$. As $\beta=t^{8k}$ is much smaller than $pr^{k-1}$, there is always a choice.

\emph{Second step.} We assign the other edges $e$ of $\widehat E$, one after the other, to an index $i$ with $e\subset R_i^2$ such that no edge which meets $e$ has been assigned to $i$ before in this step. At most $k\cdot2pN$ indices are excluded. As $p=t^{k+1}$ is much smaller than $r^k$, there is always a choice by (b).

In the class $i$ the first step uses points of $(\widehat V^i\setminus R_i)\cup R_i^1$, and the second one points of $R_i^2$. So the edges assigned to $i$ form a matching, with the required properties.
\end{proof}

It is essential that the random sets are good for all $\widehat E$ and $\widehat V^i$ simultaneously, because these sets will be what the greedy procedure leaves over. Note that nothing is said about the number of edges in $F_i$.

\section{Assigning almost all edges, and counting}\label{sec:counting}

To an \emph{assignment} $(i,e)$, with $i\in I$ and $e\in E$, we attach the set
\[
 \{e\}\cup\{(i,v):v\in e\}
\]
with $k+1$ elements. The elements of $E$ and the pairs $(i,v)$ with $i\in I$, $v\in V$ are called \emph{resources}. Let $\hyp_0$ be the $(k+1)$-uniform hypergraph on the resources whose edges are these $D|E|$ sets. The degree of a resource $e$ is $D$, the degree of $(i,v)$ is $d_E(v)\in[D-K,D]$, and two resources have at most one common assignment. A matching of $\hyp_0$ is a way to assign some edges to indices such that each class is a matching.

\subsection{Weights with prescribed margins}
For weights $w=(w_{i,e})$ on the assignments let $\marg w$ be the function on the resources whose value is the sum of the weights of the assignments containing the resource.

\begin{lemma}\label{lem:weights}
There are constants $C,c>0$ such that the following holds. Let $0<\xi\le\vartheta\le c$. Let $\hyp$ be obtained from $\hyp_0$ by deleting some resources and all assignments containing them, and suppose that every remaining resource has degree at least $(1-\vartheta)D$ in $\hyp$. Let $h$ be the function on the resources which is $0$ on the deleted ones and $1$ on the others, and suppose that for all $v\in V$, $i\in I$ and $a,b\le\rho$
\begin{equation}\label{eq:defects}
 \Bigl|\sum_{i'\in I}h_{i',v}-\sum_{e\ni v}h_e\Bigr|\le\xi N,\qquad\Bigl|\frac1{k_a}\sum_{x\in V_a}h_{i,x}-\frac1{k_b}\sum_{x\in V_b}h_{i,x}\Bigr|\le\xi N .
\end{equation}
Then there are weights $w$ on the assignments of $\hyp$ with $|Dw_{i,e}-1|\le C\vartheta$ and $|\marg w-h|\le C\xi$ everywhere.
\end{lemma}
\begin{proof}
For $y\in\R^V$ let $s_a(y)=\frac1{k_a}\sum_{v\in V_a}y_v$, let $\bar s$ be the mean of $s_1(y),\dots,s_\rho(y)$, and
\[
 \mathcal Py=y-\sum_a(s_a(y)-\bar s)\frac{k_a}{|V_a|}\ind_{V_a}\in\mathcal W .
\]
Then $\norm{\mathcal Py}\le C\norm y$ and $\norm{y-\mathcal Py}\le\frac CN\max_{a,b}|s_a(y)-s_b(y)|$. For a function $\varrho$ on the resources let $\varrho_i=(\varrho_{i,v})_{v\in V}$ and $\bar\varrho=\sum_i\varrho_i$, and
\[
 (L\varrho)_{i,e}=\frac{\varrho_e}D+\Bigl(S\mathcal P\bigl(\varrho_i-\tfrac1D\bar\varrho\bigr)\Bigr)_e,
\]
with $S$ as in \hc I. We have $\norm{L\varrho}\le\frac CN\norm\varrho$. At a resource $e$ we get $(\marg L\varrho)_e=\varrho_e$, because $\sum_i(\varrho_i-\frac1D\bar\varrho)=0$. At a resource $(i,v)$
\[
 (\marg L\varrho)_{i,v}=\frac1D\sum_{e\ni v}\varrho_e+\Bigl(\mathcal P\bigl(\varrho_i-\tfrac1D\bar\varrho\bigr)\Bigr)_v
 =\varrho_{i,v}+\frac1D\Bigl(\sum_{e\ni v}\varrho_e-\bar\varrho_v\Bigr)-\Bigl((1-\mathcal P)\bigl(\varrho_i-\tfrac1D\bar\varrho\bigr)\Bigr)_v .
\]
So $\norm{\marg L\varrho-\varrho}\le C\xi'$ if \eqref{eq:defects} holds for $\varrho$ with $\xi'$ instead of $\xi$. The expressions between the bars in \eqref{eq:defects} are linear in $\varrho$, and they vanish for $\varrho=\marg w$, for all weights $w$. Hence they have the same values for $h$ and for $h-\marg w$.

Start with $w=1/D$ on the assignments of $\hyp$ and $w=0$ on the others, and replace repeatedly $w$ by $w+\Pi L\varrho$, where $\varrho=h-\marg w$ and $\Pi$ is the restriction to the assignments of $\hyp$. The new residual vanishes on the deleted resources. On the other ones it is
\[
 \varrho-\marg\Pi L\varrho=(\varrho-\marg L\varrho)+\marg(1-\Pi)L\varrho ,
\]
which is at most $C\xi+\vartheta D\cdot\frac CN\norm\varrho\le C\xi+\frac14\norm\varrho$ in absolute value, if $\vartheta\le c$. After finitely many steps $\norm\varrho\le2C\xi$. The first residual is at most $\vartheta$, so the changes of the weights add up to at most $\frac CN\vartheta$.
\end{proof}

\subsection{The random greedy procedure}
\begin{proposition}\label{prop:greedy}
Let $N^{1.9}\le M\le N^2$, and let $\hyp$ be a $(k+1)$-uniform hypergraph in which two vertices have at most one common edge, with $(k+1)M(1-O(\theta))\le|V(\hyp)|\le(k+1)M$. Let $w$ be positive weights on its edges, at most $(1+O(\theta))/D$, such that for every vertex $u$ the sum of the weights of the edges containing $u$ differs from $1$ by at most $N^{-1/4}$. Let $(S,m)$ be at most $N^3$ pairs of a set $S\subset V(\hyp)$ and a number $m$ with $|S|\le m$ and $N^{0.7}\le m\le(k+1)M$. Then there are at least
\[
 \exp\bigl(M(\log D-k-O(\theta\log N))\bigr)
\]
matchings of $\hyp$ which have $M(1-O(\theta))$ edges and leave at most $\beta m/2$ vertices of each $S$ uncovered.
\end{proposition}
\begin{proof}
We add the pair $(V(\hyp),(k+1)M)$ to the pairs $(S,m)$. Let
\[
 \tau=\frac1{(1+\beta)M},\qquad p_j=1-j\tau,\qquad p_*=\frac\beta4,\qquad J=\Bigl\lfloor\frac{1-p_*}\tau\Bigr\rfloor .
\]
Let $V_0=V(\hyp)$. For $j=0,1,\dots,J-1$, given the set $V_j$ of the vertices which are still present, select at most one edge $f\subset V_j$, each with probability $\tau w_f/p_j^{k+1}$, and remove its vertices. The selected edges form a matching. The idea is that a vertex is still present at the time $j$ with probability about $p_j$. For every vertex $u$, present or not, and for every pair $(S,m)$ let
\[
 D_u(j)=\sum_{f\ni u,\ f\setminus\{u\}\subset V_j}w_f,\qquad X_S(j)=\frac{|S\cap V_j|}m,
\]
and let $Z_j$ be the maximum of $|D_u(j)/p_j^k-1|$ and of $|X_S(j)/p_j-|S|/m|$ over all $u$ and $(S,m)$. So $Z_0\le N^{-1/4}$. We stop the procedure at the first time $j$ such that $Z_j>\beta/20$. Before this time we have $|V_j|\le(k+1)Mp_j(1+Z_j)$, so the sum of the probabilities of the edges is at most
\[
 \frac\tau{k+1}\sum_{u\in V_j}\frac{D_u(j)}{p_j^{k+1}}\le\frac\tau{k+1}|V_j|\frac{1+Z_j}{p_j}\le\frac{(1+Z_j)^2}{1+\beta}<1 ,
\]
and the procedure is well defined. A vertex $u\in V_j$ is removed in the step $j$ with probability
\begin{equation}\label{eq:remove}
 \frac{\tau D_u(j)}{p_j^{k+1}}=\frac\tau{p_j}(1+\epsilon),\qquad|\epsilon|\le Z_j,
\end{equation}
and two given vertices are removed together with probability at most $2\tau/(Dp_j^{k+1})$.

\emph{Concentration.} Let $\E_j$ be the expectation given the steps before $j$. An edge counted by $D_u(j)$ is lost if one of its $k$ vertices different from $u$ is removed. So by \eqref{eq:remove} $\E_jD_u(j+1)=D_u(j)(1-k\frac\tau{p_j}(1+\epsilon))$ with $|\epsilon|\le Z_j+C/(Dp_j^k)$, and in the same way $\E_jX_S(j+1)=X_S(j)(1-\frac\tau{p_j}(1+\epsilon))$ with $|\epsilon|\le Z_j$. Let $Y_j$ be one of the normalised quantities $D_u(j)/p_j^k$ and $X_S(j)/p_j$; they are at most $2$ before the stopping time. Since $p_{j+1}=p_j(1-\tau/p_j)$, and since $\tau/p_j\le\tau/p_*$ is small,
\[
 |\E_jY_{j+1}-Y_j|\le Y_j\,\biggl|\frac{1-k\frac\tau{p_j}(1+\epsilon)}{(1-\frac\tau{p_j})^k}-1\biggr|\le3k\,\frac\tau{p_j}\Bigl(Z_j+\frac C{Dp_*^k}+\frac{C\tau}{p_*}\Bigr)
\]
for $Y_j=D_u(j)/p_j^k$, and the same bound holds for $Y_j=X_S(j)/p_j$, with $k$ replaced by $1$ in the middle.
Consider the martingale formed by the centred increments of $Y_j$, stopped at the stopping time. At most $k+1$ vertices are removed in a step, and each of them has at most one common edge with $u$. So $D_u$ changes by at most $C/D$ in a step, and the expected change is at most $C\tau p_j^{k-1}$. Hence for $Y_j=D_u(j)/p_j^k$ the sum of the conditional variances is at most $C/(Dp_*^{k+1})$, and the increments are at most $C/(Dp_*^k)$. For $Y_j=X_S(j)/p_j$ the corresponding bounds are $C/(mp_*^2)$ and $C/(mp_*)$, because $X_S$ changes by at most $C/m$ and by at most $C\tau$ in expectation. For a martingale with increments at most $B$ and sum of conditional variances at most $A$ one has
\begin{equation}\label{eq:freedman}
 \PP(|\text{martingale}|\ge\lambda)\le2\exp\bigl(-c\min(\lambda^2/A,\lambda/B)\bigr).
\end{equation}
With $\lambda=N^{-1/5}$ the exponent is at least a positive power of $N$ in all cases, since $m\ge N^{0.7}$, $D\ge c_0N$, and $p_*$ is at least $N^{-c'}$ with a small $c'$. So with probability $1-o(1)$ all these martingales are at most $N^{-1/5}$ in absolute value at all times. Since $\sum_{l<j}\tau/p_l\le\log(1/p_j)\le\log(1/p_*)$, we then have up to and including the stopping time
\[
 Z_j\le3N^{-1/5}+3k\sum_{l<j}\frac\tau{p_l}Z_l,\qquad\text{hence}\qquad Z_j\le3N^{-1/5}p_*^{-3k}=o(\beta)
\]
by the choice of $a$ in Section~\ref{ss:conventions}. Therefore the procedure is not stopped before the step $J$. At the end, the uncovered vertices of $S$ are those which are still present; their number is at most $p_Jm(1+Z_J)\le\beta m/2$, since $p_J\le p_*+\tau$. For $S=V(\hyp)$ this shows that $M(1-O(\theta))$ edges are selected.

\emph{Counting.} Consider a matching with $l=M(1-O(\theta))$ edges. If the procedure selects exactly its edges, there is an injection from the matching to the set of the steps; for a given injection, the probability that each edge is selected at the prescribed time is at most the product of the numbers $\tau w_f/p_j^{k+1}$. So the probability that this matching is the result is at most
\[
 \Bigl(\frac{(1+O(\theta))\tau}D\Bigr)^lJ!\prod_{j<J}p_j^{-(k+1)} .
\]
Here $l\log(D/\tau)=M(\log D+\log M)+O(\theta M\log N)$. As $J\le1/\tau=(1+\beta)M$, we have $\log J!\le M\log M-M+O(\theta M\log N)$. Finally $\sum_{j<J}\log(1/p_j)\le\frac1\tau\int_0^1\log\frac1{1-x}\dif x=\frac1\tau$, which gives $(k+1)M+O(\theta M)$ for the last factor. Altogether the probability is at most
\[
 \exp\bigl(-M\log D+kM+O(\theta M\log N)\bigr).
\]
The matchings with the required properties have together a probability of at least $\frac12$, so their number is at least as stated.
\end{proof}

The inequality \eqref{eq:freedman} follows by the usual method: for $|\lambda'|\le1/B$ the conditional exponential moment of an increment $\zeta$ is at most $\exp(C\lambda'^2\E_j\zeta^2)$; multiply over the steps, and choose $\lambda'=c\min(\lambda/A,1/B)$.

\section{Lists of corrections}\label{sec:lists}

\subsection{Terminology}\label{ss:terminology}
Let $X$ be a finite set, whose elements are called \emph{columns}; the indices $i\in I$ are the \emph{rows}. A \emph{place} is an element $(i,x)$ of $I\times X$. An \emph{operation} is a matrix in $\Z^{I\times X}$ with entries in $\{-1,0,1\}$. It \emph{uses} the places where its entry is not $0$, \emph{positively} or \emph{negatively} according to the sign. A \emph{list} is a finite family of operations. A sublist is called \emph{clean} if no place is used twice positively, and no place is used twice negatively. A list \emph{generates} a matrix if this matrix is the sum of a clean sublist. Let $\bv_i$ and $\bv_x$ be the unit vectors.

First let $X=V$. Let $\Gamma\subset I\times V$ be a set of places, each of them with a given sign. A \emph{table of defects} carried by $\Gamma$ is a matrix $\Delta\in\{-1,0,1\}^{I\times V}$ which vanishes outside $\Gamma$, whose non-zero entries have the given signs, and such that there are integers $\delta_i$ with
\begin{equation}\label{eq:defect}
 \sum_{i\in I}\Delta_{iv}=0\ (v\in V),\qquad\sum_{v\in V_a}\Delta_{iv}=k_a\delta_i\ (a\le\rho),\qquad\sum_{v\in V}\Delta_{iv}\phi(v)=0\quad(i\in I).
\end{equation}
In the application, $1+\Delta_{iv}$ will be the number of edges containing $v$ in the class $i$, and $\delta_i$ is the number of edges which this class has in excess.

We use two kinds of operations between two indices $i\ne j$. The \emph{move} of an edge $e\in E$ from $i$ to $j$ is
\[
 (\bv_i-\bv_j)\Bigl(\sum_{x\in e}\bv_x\Bigr)^\T .
\]
It uses the places $(i,x)$ positively and $(j,x)$ negatively, for $x\in e$. A \emph{balanced operation} is
\begin{equation}\label{eq:operation}
 (\bv_i-\bv_j)\Bigl(\sum_{l=1}^\kappa(\bv_{x_l}-\bv_{y_l})\Bigr)^\T,
\end{equation}
where the pairs $(x_l,y_l)$ are as in the hypothesis \hc X; they are part of the operation.

\begin{theorem}\label{thm:lists}
Let $\Gamma$ and $\Phi\subset I\times V$ be disjoint sets with at most $N^{1-0.99a}$ elements in each row and each column, let signs be given on $\Gamma$, and let $\Psi\subset E$ with $|\Psi|=o(N^2)$. For $N$ large there is a list of moves and balanced operations with the following properties.
\begin{enumerate}
\item[(a)] It generates all tables of defects carried by $\Gamma$.
\item[(b)] It uses the places of $\Gamma$ only with the given sign, and does not use the places of $\Phi$.
\item[(c)] Each place is used by $O(1)$ operations of the list. For each place $(i,x)$ and each index $j$ at most one operation between $i$ and $j$ uses $(i,x)$ positively.
\item[(d)] Each row and each column contains at most $N^{1-a/13}$ used places.
\item[(e)] The edges which are moved are different and not in $\Psi$. A place used by a move is not in $\Gamma$, is used by one move only, and no other operation uses it with the same sign.
\end{enumerate}
\end{theorem}

The list depends on $\Gamma$, its signs, $\Phi$, $\Psi$ and the labels, but \emph{not} on the table of defects. The rest of this section contains the proof.

\subsection{Moving edges}\label{ss:moves}

\begin{lemma}\label{lem:halving}
Let $J$ be a set with $m\ge1$ elements. There is a directed graph whose vertices are the elements of $J$ and $O(m\log(2m))$ others, called \emph{formal}, with in- and outdegrees at most $3$, such that for every $f\in\{-1,0,1\}^J$ with sum $0$ there is a set of arcs with
\[
 \sum_{u\to v}(\bv_u-\bv_v)=f .
\]
Here the sum is over the arcs of this set, and $f$ is extended by $0$ to the formal vertices.
\end{lemma}
\begin{proof}
This is \cite[Lemma~5.1]{V}; the proof is short. Let $2^s\ge m$ be the smallest possible power of $2$. The formal vertices are divided into \emph{levels} $0,\dots,s$ of $2^s$ vertices each; each vertex of the level $l<s$ has a copy on the level $l+1$, and each $i\in J$ has a copy on the level $0$. Divide the level $l$ into $2^l$ blocks of $2^{s-l}$ vertices, such that each block corresponds to two blocks of the level $l+1$, its halves; for $l<s$ pair the vertices $v$ of the first half with the vertices $v'$ of the second. The graph has the arcs in both directions between each vertex and its copy, and between $v$ and $v'$ for each pair.

Let $f$ be given. If $f_i=1$ take the arc from $i$ to its copy, if $f_i=-1$ the arc from the copy to $i$. This gives $f$ on $J$ and $-f^0$ on the level $0$, where $f^0$ is a copy of $f$ completed by zeros. Suppose that on a level $l<s$ it remains to generate $f^l$, with values in $\{-1,0,1\}$ and sum $0$ in each block. In a block, the numbers $\frac12(f^l_v+f^l_{v'})$, for $v$ in the first half, have the sum $0$. So an even number of them are not integers. Round one half of these up and the other half down. This gives integers $g_v$ with sum $0$, and with $g_{v'}=f^l_v+f^l_{v'}-g_v$ also the second half has the sum $0$. All $g_v,g_{v'}$ and all differences $f^l_v-g_v=g_{v'}-f^l_{v'}$ are in $\{-1,0,1\}$. So arcs between $v$ and $v'$ generate $f^l-g$. Then arcs between the level $l$ and the level $l+1$ generate $g$ on the level $l$ and $-f^{l+1}$ on the next one, where $f^{l+1}$ is a copy of $g$. On the level $s$ the blocks have one element, so $f^s=0$.
\end{proof}

\begin{proposition}\label{prop:moves}
Let $0<\alpha<1$ and $c_2>0$ be fixed, let $|E|\ge c_2N^2$, let $\Gamma$ and $\Phi$ be disjoint sets of places with at most $N^{1-\alpha}$ elements in each row and each column, let signs be given on $\Gamma$, and let $\Psi\subset E$ with $|\Psi|\le\frac{c_2}2N^2$. For $N$ large there is a list of moves, which does not depend on a table of defects, such that the following holds.
\begin{enumerate}
\item[(a)] The edges which are moved are different and not in $\Psi$. The places of $\Gamma\cup\Phi$ are not used, and each other place is used by at most one move. Each row and each column contains at most $CN^{1-\alpha}\log N$ used places, with $C=C(k,c_0,c_2)$.
\item[(b)] Let $\Gamma_1$ be the set of all used places. For every table of defects $\Delta$ carried by $\Gamma$ there is a sublist with sum $\Delta^0$, such that $\Delta'=\Delta-\Delta^0$ has entries in $\{-1,0,1\}$ and satisfies \eqref{eq:defect} with $\delta_i=0$ for all $i$. The matrix $\Delta'$ vanishes outside $\Gamma\cup\Gamma_1$, it is equal to $\Delta$ on $\Gamma$, and at a place of $\Gamma_1$ it is $0$ or has the sign \emph{opposite} to that of the move which uses this place.
\end{enumerate}
\end{proposition}
So $\Delta'$ is a table of defects carried by $\Gamma\cup\Gamma_1$, with signs which are known in advance, and its sums over the parts $V_a$ are $0$ in each row.
\begin{proof}
Let $b=\lfloor N^{1-\alpha}\rfloor$. As $k_1\ge1$, \eqref{eq:defect} gives $|\delta_i|\le b$.

\emph{The list.} Take the graph of Lemma~\ref{lem:halving} for a set $J$ with $Db$ elements. Attach $b$ elements of $J$ to each index, and distribute the $O(Nb\log N)$ formal vertices over the indices as evenly as possible. So each index has at most $C_3b\log N$ arcs. We ignore the arcs whose two ends belong to the same index. For each other arc $u\to v$, from a vertex of $i$ to a vertex of $j$, we choose an edge $e_{uv}\in E$ and put its move from $i$ to $j$ into the list. There are $m_0\le C_4Nb\log N=o(N^2)$ such arcs. We treat them one after the other, and require the following.
\begin{itemize}
\item The edge $e_{uv}$ is not in $\Psi$ and has not been chosen before.
\item For $x\in e_{uv}$ the places $(i,x)$ and $(j,x)$ are not in $\Gamma\cup\Phi$ and have not been used before.
\item No $x\in e_{uv}$ is already contained in $C_5b\log N$ chosen edges.
\end{itemize}
The last two conditions exclude at most
\[
 4N^{1-\alpha}+2kC_3b\log N+\frac{km_0}{C_5b\log N}\le o(N)+\frac{kC_4}{C_5}N
\]
points $x$, and each point is in at most $N$ edges. For $C_5=4kC_4/c_2$ they exclude at most $(\frac{c_2}4+o(1))N^2$ edges. The first condition excludes at most $\frac{c_2}2N^2+m_0$ edges. So there is always a choice. A row contains at most $kC_3b\log N$ used places. A column $x$ contains at most $2(C_5b\log N+1)$, since each chosen edge containing $x$ uses two places of this column. This proves (a).

\emph{Its use.} Let $\Delta$ be a table of defects. Summing the second equation of \eqref{eq:defect} over $i$ gives $\sum_i\delta_i=0$. Let $f\in\{-1,0,1\}^J$ have, for each $i$, exactly $|\delta_i|$ non-zero values on the $b$ elements attached to $i$, all with the sign of $\delta_i$. Then $f$ has the sum $0$. Take the moves which correspond to the arcs given by the lemma, and let $\Delta^0$ be their sum. Let $i(u)$ be the index of a vertex $u$. For each $a\le\rho$
\[
 \sum_{x\in V_a}\Delta^0_{\cdot x}=k_a\sum_{u\to v}(\bv_{i(u)}-\bv_{i(v)})=k_a\sum_uf_u\bv_{i(u)}=k_a\sum_i\delta_i\bv_i ,
\]
where the ignored arcs may be included, since they contribute $0$. So the sums of $\Delta'$ over the parts are $0$ in each row. The column sums of $\Delta$ and of all moves are $0$. Moreover $\sum_x\Delta^0_{ix}\phi(x)=0$, because $\sum_{x\in e}\phi(x)=0$ for all $e\in E$. So $\Delta'$ satisfies \eqref{eq:defect} with $\delta_i=0$. The places of $\Gamma_1$ are not in $\Gamma$, and each of them is used by one move only. This gives the other statements.
\end{proof}

\subsection{Rectangles}\label{ss:rectangles}
For $i\ne j$ in $I$ and $x\ne y$ in $X$ the \emph{rectangle} $\rect{(i,x)}{(j,y)}$ is the operation $(\bv_i-\bv_j)(\bv_x-\bv_y)^\T$. It uses $(i,x)$ and $(j,y)$ positively, and $(i,y)$ and $(j,x)$ negatively. A matrix has \emph{zero margins} if all its row sums and column sums are $0$.

\begin{proposition}\label{prop:rect}
Let $0<\alpha<1$ and $c_0>0$ be fixed. Let $I$ and $X$ be sets with $c_0N\le|I|\le N$ and $N/(\log N)^2\le|X|\le N$. Let $\Gamma\subset I\times X$ and $\Phi\subset I\times X$ be disjoint, with at most $N^{1-\alpha}$ elements in each row and each column, and let signs be given on $\Gamma$. For $N$ large there is a list of rectangles with the following properties.
\begin{enumerate}
\item[(a)] It generates all matrices in $\{-1,0,1\}^{I\times X}$ with zero margins which vanish outside $\Gamma$ and whose non-zero entries have the given signs.
\item[(b)] It uses the places of $\Gamma$ only with the given sign, and does not use the places of $\Phi$.
\item[(c)] Each place is used by $O(1)$ rectangles of the list. For each place $(i,x)$ and each row $j\ne i$ there is at most one rectangle with the rows $i$ and $j$ which uses $(i,x)$ positively, and at most one which uses it negatively.
\item[(d)] Each row and each column contains at most $N^{1-0.33\alpha}$ used places.
\end{enumerate}
\end{proposition}

The main case is \cite[Proposition~5.4]{V}. There $|I|=n$, and it is assumed that $n/(\log n)^2\le|X|\le n$ and that each row and each column contains at most $n^{1-\alpha}$ elements of $\Gamma$ and of $\Phi$; the statements (a), (b), (c) are the same, and in (d) there is the bound $C_\alpha n^{1-\alpha/3}(\log n)^2$, for $n\ge n_0(\alpha)$. But for us $|X|$ may be larger than $|I|$. For $\PG(2d-1,2)$ and $\AG(d,3)$, for instance, we need the case $X=V$, and $|V|=2|I|+1$.

\begin{proof}
Let $n=|I|$. \emph{First case: $|X|\le n$.} As $n\ge c_0N$, we have $N^{1-\alpha}\le n^{1-0.995\alpha}$ for $N$ large, and $|X|\ge n/(\log n)^2$. So we can apply the proposition of \cite{V} with $0.995\alpha$ instead of $\alpha$. The bound in (d) is at most $N^{1-0.33\alpha}$, since $\frac13\cdot0.995>0.33$. This remains true if $\Gamma$ and $\Phi$ have up to $CN^{1-\alpha}\log N$ elements in each row and each column.

\emph{Second case: $|X|>n$.} Divide $X$ into $r=\lceil|X|/n\rceil\le\lceil1/c_0\rceil$ parts $X_1,\dots,X_r$ whose sizes differ by at most $1$. Each of them has at most $n$ and at least $\frac n2-1$ elements. A matrix as in (a) has zero row sums on $X$, but not necessarily on each part. We correct this as in the proof of Proposition~\ref{prop:moves}, with rectangles instead of moves.

\emph{Rectangles of the first kind.} Let $b=\lfloor N^{1-\alpha}\rfloor$. For each $a\in\{2,\dots,r\}$ take the graph of Lemma~\ref{lem:halving} for a set $J$ with $nb$ elements, attach $b$ elements of $J$ to each index $i\in I$, distribute the formal vertices over the indices as evenly as possible, and ignore the arcs whose two ends belong to the same index. For each other arc, from a vertex of $i$ to a vertex of $j$, choose columns $x\in X_a$ and $y\in X_1$, and put $\rect{(i,x)}{(j,y)}$ into the list. We choose them one after the other such that the four places $(i,x),(j,x),(i,y),(j,y)$ are not in $\Gamma\cup\Phi$ and have not been used before, and such that no column is chosen more than $C'b\log N$ times. There are at most $CNb\log N$ arcs, and at most $Cb\log N$ for each index. So at most $4N^{1-\alpha}+Cb\log N+\frac C{C'}N$ columns are excluded, and if $C'$ is large this is less than $\frac n4$; hence there is always a choice in $X_a$ and in $X_1$. Let $\Gamma_1$ be the set of the places which are used. Each of them is used by one rectangle of the first kind, and each row and each column contains at most $CN^{1-\alpha}\log N$ of them. Let $\Gamma_+=\Gamma\cup\Gamma_1$, where a place of $\Gamma_1$ gets the sign \emph{opposite} to that of its rectangle.

\emph{Rectangles of the second kind.} For each $a\in\{1,\dots,r\}$ apply the first case to the table $I\times X_a$ and to the parts of $\Gamma_+$ and $\Phi$ in it. The list consists of the rectangles of both kinds.

\emph{Property} (a). Let $\Delta$ be a matrix as in (a). For $a\ge2$ let $s_i=\sum_{x\in X_a}\Delta_{ix}$. Then $|s_i|\le b$ and $\sum_is_i=0$. Let $f\in\{-1,0,1\}^J$ have, for each $i$, exactly $|s_i|$ non-zero values on the elements attached to $i$, all with the sign of $s_i$. The arcs which the lemma gives for $f$ correspond to rectangles of the first kind. Each rectangle $\rect{(i,x)}{(j,y)}$ has the row sums $\bv_i-\bv_j$ on $X_a$ and $-(\bv_i-\bv_j)$ on $X_1$. So the sum of these rectangles has the row sums $s_i$ on $X_a$, $-s_i$ on $X_1$, and $0$ on the other parts. Subtract from $\Delta$ these sums for all $a\ge2$, and let $\Delta'$ be the result. Its row sums are $0$ on $X_2,\dots,X_r$, and hence also on $X_1$, because they are $0$ on $X$. Its column sums are $0$. Since each place of $\Gamma_1$ is used by one rectangle of the first kind only, and is not in $\Gamma$, the matrix $\Delta'$ is equal to $\Delta$ on $\Gamma$, it is $0$ or has the sign given in $\Gamma_+$ on $\Gamma_1$, and it vanishes elsewhere. So on each table $I\times X_a$ it is the sum of a clean sublist of the rectangles of the second kind. Together with the chosen rectangles of the first kind we obtain a sublist with the sum $\Delta$. It is clean: a place outside $\Gamma_1$ is used only by rectangles of the second kind, for the one table which contains it; a place of $\Gamma_1$ is used at most once by a chosen rectangle of the first kind, with one sign, and at most once by one of the second kind, with the other sign.

\emph{Properties} (b), (c), (d). For (b) note that the rectangles of the first kind do not use $\Gamma\cup\Phi$, and that those of the second kind use $\Gamma$ only with the given sign and do not use $\Phi$. For (c) let $(i,x)$ be a place. It belongs to one table $I\times X_a$. If it is not in $\Gamma_1$, only the rectangles of the second kind for this table use it, and (c) holds by the first case. If it is in $\Gamma_1$, then with one of the two signs it is used by exactly one rectangle of the list, which is of the first kind; and with the other sign it is used only by rectangles of the second kind for this table, at most one of them for each $j$. Finally consider (d). The rectangles of the first kind use at most $CN^{1-\alpha}\log N$ places in each row and each column. Those of the second kind use at most $C_\alpha n^{1-0.995\alpha/3}(\log n)^2$ places in each row and each column of each of the $r\le\lceil1/c_0\rceil$ tables. For $N$ large the sum is at most $N^{1-0.33\alpha}$.
\end{proof}

\subsection{Corrections which respect the labels}\label{ss:labels}
\begin{proof}[Proof of Theorem~\ref{thm:lists}]
Apply Proposition~\ref{prop:moves} with $\alpha=0.99a$; by \eqref{eq:sizeE} we can take $c_2=c_0/(2k)$. Let $\Gamma_1$ be as there, and let $\Gamma_+=\Gamma\cup\Gamma_1$, where the places of $\Gamma_1$ get the sign opposite to that of their move. It has at most $N^{1-0.98a}$ elements in each row and each column. By part (b) of the proposition it is sufficient to find a list of balanced operations which generates all tables of defects $\Delta'$ carried by $\Gamma_+$ whose row sums on all parts $V_a$ are $0$, and which has the properties (b), (c), (d) for $\Gamma_+$ and $\Phi$. Indeed, the union with the list of the moves then has the property (e), and also (c), because a place which is used positively by a move is not used positively by any other operation. The union of the two sublists for $\Delta$ is clean: at a place of $\Gamma_1$ the first one has at most one operation, with one sign, and the second one at most one, with the other sign; the other places are used by the second one only.

If $H_0$ is trivial, we apply Proposition~\ref{prop:rect} to the tables $I\times V_a$, and the rectangles are balanced operations with $\kappa=1$. Let $H_0$ be non-trivial. The following argument is that of \cite[Section~6]{V}, where the points of $V_1$ are used for the digits.

\emph{Digits and relations.} Let $\Digits$ be the set of the digits in \hc L, for all $h_j$. As $\lfloor\log_2(m-1)\rfloor+1\le2\log_2m$ for $m\ge2$, there are at most $2\log_2|H|$ digits. They are different from $0$, and every element of $H_0$ is the sum of the digits in a subset of $\Digits$. (We count the digits which belong to different $h_j$ as different.) For $v\in\Z^\Digits$ let $\ev(v)\in H_0$ be the sum of the digits with the multiplicities $v$. We need a basis of the group $\{v:\ev(v)=0\}$ with small coefficients. It is sufficient to consider one $h_j$, of order $m$, with the digits $2^\nu h_j$ for $0\le\nu\le l$; then $\ev(v)=0$ if and only if $m$ divides $\sum_\nu2^\nu v_\nu$. Consider the \emph{relations}
\[
 \gamma_\nu=2\bv_\nu-\bv_{\nu+1}\quad(0\le\nu<l),\qquad\gamma_*\quad\text{with}\quad\sum_\nu2^\nu(\gamma_*)_\nu=m ,
\]
where $\gamma_*=2\bv_l$ if $m=2^{l+1}$, and otherwise $\gamma_*$ is given by the binary digits of $m<2^{l+1}$. Let $\ev(v)=0$. The coefficient of $\gamma_*$ must be $c_*=\frac1m\sum_\nu2^\nu v_\nu$, and $|c_*|\le2\norm v$ because $\sum_\nu2^\nu<2m$. Then $v'=v-c_*\gamma_*$ satisfies $\sum_\nu2^\nu v'_\nu=0$ and $\norm{v'}\le5\norm v$, and $v'=\sum_\nu c_\nu\gamma_\nu$ if and only if $v'_0=2c_0$, $v'_\nu=2c_\nu-c_{\nu-1}$ for $0<\nu<l$, and $v'_l=-c_{l-1}$. These equations determine $c_0,c_1,\dots$ successively; the numbers obtained are integers and satisfy the last equation because $\sum_\nu2^\nu v'_\nu=0$, and $|c_\nu|\le\frac12(5\norm v+|c_{\nu-1}|)\le5\norm v$. So every $v$ with $\ev(v)=0$ is in exactly one way an integer combination of the relations, and the coefficients are at most $5\norm v$. By uniqueness they are additive functions of $v$. Let $\Rel$ be the set of all relations, for all $h_j$; $|\Rel|=|\Digits|$. The sum of the absolute values of the entries of a relation is at most $1+2\log_2|H|$.

\emph{Main operations.} Apply Proposition~\ref{prop:rect} with $\alpha=0.98a$ to the tables $I\times V_a$ and to the parts of $\Gamma_+$ and $\Phi$ in them. Let $\Lis_0$ be the union of these lists, let $\Gamma_0\supset\Gamma_+$ be the union of $\Gamma_+$ and of the set of all places which are used, and let $L_0=N^{1-0.32a}$. As $0.33\cdot0.98>0.32$, for $N$ large $\Gamma_0$ has at most $L_0$ elements in each row and column, and each index occurs in at most $L_0$ rectangles. We add to each rectangle $\rect{(i,x)}{(j,y)}$ of $\Lis_0$ a formal term
\[
 (\bv_i-\bv_j)v^\T,\qquad v\in\{0,1\}^\Digits,\quad\ev(v)=\phi(y)-\phi(x).
\]
Here the digits are formal columns. Let $\Delta'$ be a table of defects as above. It is the sum of a clean sublist of $\Lis_0$. Let $w_i\in\Z^\Digits$ be the sum of the terms added in the row $i$ to the rectangles of this sublist. Then $\norm{w_i}\le L_0$, $\sum_iw_i=0$, and $\ev(w_i)=-\sum_v\Delta'_{iv}\phi(v)=0$ by \eqref{eq:defect}.

\emph{Carries.} Write $-w_i=\sum_{\gamma\in\Rel}c_{i,\gamma}\gamma$. Then $|c_{i,\gamma}|\le5L_0$, and $\sum_ic_{i,\gamma}=0$ for each $\gamma$. For each $\gamma$ we prepare a list of formal operations $(\bv_i-\bv_j)\gamma^\T$ from which all such families $(c_{i,\gamma})_i$ can be realised. Take the graph of Lemma~\ref{lem:halving} for a set $J$ with $D\lceil5L_0\rceil$ elements, attach $\lceil5L_0\rceil$ elements of $J$ to each index, and distribute the formal vertices over the indices as evenly as possible. For each arc between vertices which belong to different indices $i,j$, put $(\bv_i-\bv_j)\gamma^\T$ into the list. If $(c_{i,\gamma})_i$ is given, let $f\in\{-1,0,1\}^J$ have, for each $i$, exactly $|c_{i,\gamma}|$ non-zero values on the elements attached to $i$, all with the sign of $c_{i,\gamma}$. The arcs of the lemma give operations with the sum $\sum_ic_{i,\gamma}\bv_i\gamma^\T$. For each $\gamma$, each index occurs in $O(L_0\log N)$ operations of this list. After the main operations and the carries, the sum of all terms in the formal columns is $0$, in each row and for each digit.

\emph{Realisation of the digits.} We call each unit of a formal term $\pm\bv_s$, $s\in\Digits$, in a main operation or in a carry an \emph{occurrence} of the digit $s$; so a coefficient $2$ gives two occurrences. An occurrence has two indices $i,j$, and opposite signs in the two rows. Each index has at most $L_1=CL_0(\log N)^3$ occurrences. For each $s\in\Digits$ choose a set $\Pairs_s$ of $M_0=\lfloor c_0N/(8|\Digits|)\rfloor$ ordered pairs $P=(P^+,P^-)$ of points of $V_1$ with $\phi(P^+)-\phi(P^-)=s$, such that all pairs, for all $s$, are disjoint. This is possible: at most $c_0N/4$ points are used in all, and each of them excludes at most one of the $c_0N$ disjoint pairs which exist by \hc L.

To each occurrence of $s$, with indices $i$ and $j$, we attach a pair $P\in\Pairs_s$, and replace $\bv_s$ by $\bv_{P^+}-\bv_{P^-}$. We require that $(i,P^\pm)$ and $(j,P^\pm)$ are not in $\Gamma_0\cup\Phi$, and that $P$ has not been attached to another occurrence with one of the indices $i,j$. These conditions exclude at most $C(L_0+N^{1-0.99a}+L_1)=o(M_0)$ pairs. Among the others we choose a pair which has been used as rarely as possible; so each pair is attached to at most $CL_1\log N$ occurrences. Now the main operations and the carries have become balanced operations with $\kappa\le1+2\log_2|H|$, and all their pairs, except for the pair $(x,y)$ of a main operation, are in $V_1$. The sum of the labels is $\phi(x)-\phi(y)+\ev(v)=0$ for a main operation and $\ev(\gamma)=0$ for a carry, and the points are different by construction.

\emph{Equalisation of the pairs.} For a digit $s$ let $Z^s$ be the matrix with the rows $i\in I$ and the columns $P\in\Pairs_s$ whose entry $Z^s_{iP}$ is the sum of the signs in the row $i$ of the occurrences which are attached to $P$ and belong to the operations used for $\Delta'$. By construction each place $(i,P)$ belongs to at most one occurrence of the whole list. So $Z^s$ has entries in $\{-1,0,1\}$, and each place has only one possible sign, known in advance. The column sums of $Z^s$ are $0$, because each occurrence has opposite signs in its two rows. The row sums are $0$, because the formal terms cancel. We apply Proposition~\ref{prop:rect} to the table $I\times\Pairs_s$, with $\alpha=a/4$, to generate $-Z^s$. The set $\Gamma^s$ consists of all places $(i,P)$ which belong to an occurrence of the list, with the opposite signs; it has at most $L_1$ elements in each row and at most $CL_1\log N$ in each column, and both are at most $N^{1-a/4}$. The forbidden places are the $(i,P)$ such that $(i,P^+)$ or $(i,P^-)$ is in $\Gamma_0\cup\Phi$; they are not in $\Gamma^s$, and there are $O(L_0+N^{1-0.99a})$ of them in each row and column. In the resulting rectangles $\rect{(i,P)}{(j,P')}$ we replace $\bv_P$ by $\bv_{P^+}-\bv_{P^-}$. This gives balanced operations with the two pairs $(P^+,P'^+)$ and $(P'^-,P^-)$ in $V_1$.

\emph{Verification.} The list consists of the main operations, the carries, and the operations of the last step for all digits. The operations chosen for $\Delta'$ add up to $\Delta'+\sum_s Z^s-\sum_sZ^s=\Delta'$, where $Z^s$ is regarded as a matrix on $I\times V_1$. The places of $\Gamma_0$ are used only by the rectangles of $\Lis_0$, so (b), (c) and the property of being clean hold for them. Consider a place $(i,P^+)$ or $(i,P^-)$ outside $\Gamma_0$. An operation uses $(i,P^+)$ with the same sign as $(i,P)$, and $(i,P^-)$ with the opposite sign. If $(i,P)\in\Gamma^s$, it belongs to one occurrence, and is used in the last step only with the opposite sign. If this occurrence is not chosen, then $Z^s_{iP}=0$, and the clean sublist of the last step does not use $(i,P)$, as only one sign is available; if it is chosen, this sublist uses $(i,P)$ once, with the opposite sign. If $(i,P)\notin\Gamma^s$, only the last step uses it. So the sublist is clean. For (c) recall that part (c) of Proposition~\ref{prop:rect} holds for positive and for negative uses; the latter are needed for the places $(i,P^-)$. Finally the occurrences use at most $2L_1$ places in each row and $CL_1\log N$ in each column, and the last step uses at most $2|\Digits|N^{1-0.33a/4}$. As $\frac{0.33}4>\frac1{13}$ and $L_0,L_1\le N^{1-0.31a}$, this proves (d).
\end{proof}

\section{Installing the corrections}\label{sec:installation}

We return to the setting of Section~\ref{sec:closing}, and suppose that the statements of Lemma~\ref{lem:typical} hold. Let
\[
 \Gamma=\{(i,v):v\in R_i\cup T_i\},
\]
with the sign $+$ for $v\in T_i$ and the sign $-$ for $v\in R_i$. By Lemma~\ref{lem:typical}(c) it has at most $3tN\le N^{1-0.99a}$ elements in each row and each column.

\begin{proposition}\label{prop:install}
There are disjoint sets $P_i\subset E\setminus E_0$ $(i\in I)$ of edges with the following properties.
\begin{enumerate}
\item[(a)] The edges of $P_i$ are subsets of $V^i$. A point $v$ has $d_{P_i}(v)=0$ if $v\in R_i$, $d_{P_i}(v)=2$ if $v\in T_i$, and $d_{P_i}(v)\in\{0,1\}$ otherwise.
\item[(b)] $|P_i|\le\sqrt q\,N$ for all $i$, and $\sum_id_{P_i}(v)\le C\sqrt q\,N$ for all $v$.
\item[(c)] For every table of defects $\Delta$ carried by $\Gamma$ there is another partition of $\bigcup_iP_i$ into sets $P'_i$ with $d_{P'_i}(v)=d_{P_i}(v)-\Delta_{iv}$ for all $i\in I$ and $v\in V$.
\end{enumerate}
\end{proposition}

The sets $P_i$ do not depend on $\Delta$.

\begin{proof}
Apply Theorem~\ref{thm:lists} to $\Gamma$, where $\Phi$ is the set of the pairs $(i,v)$ which are not admissible, and $\Psi=E_0$. Let $\Lis$ be the resulting list. For $i\in I$ let $W_i$ be the set of the points $v$ such that $(i,v)$ is in $\Gamma$ or is used by $\Lis$. Then $|W_i|\le2qN$ and $|\{i:v\in W_i\}|\le2qN$, and each index occurs in at most $CqN$ operations of $\Lis$, since each place is used $O(1)$ times.

\emph{The initial edges.} For each $i\in I$ and $x\in W_i\setminus R_i$ we define an edge $e(i,x)$ containing $x$, and if $x\in T_i$ a second one $e'(i,x)$. If $(i,x)$ is used positively by a move, let $e(i,x)$ be the edge which is moved; so this edge is $e(i,x)$ for all its points $x$. The other $e(i,x)$ and the $e'(i,x)$ will be chosen in $E$. Then $e(i,x)$ will be the initial edge of \emph{all} balanced operations which use $(i,x)$ positively. For the chosen edges let $J(i,x)$ be the set consisting of $i$ and of the other indices of these operations; it has $O(1)$ elements. We say that the points $u\ne x$ of $e(i,x)$ are \emph{listed} at each index $j\in J(i,x)$, and that those of $e'(i,x)$ are listed at $i$. The edges which are moved do not list any points; note that by Theorem~\ref{thm:lists}(e) no balanced operation uses $(i,x)$ positively if a move does. We require the following.
\begin{enumerate}
\item For each $j$ the points listed at $j$ because of different edges are different, and they belong to $V^j\setminus W_j$.
\item All chosen edges are different; they are not in $E_0$ and are not moved.
\item Each point is listed because of at most $C_2qN$ edges, where $C_2$ is a large constant.
\end{enumerate}
Such a choice is possible, one edge after the other. If the points of $e(i,x)$ are listed at $j\ne i$, there is an operation between $i$ and $j$ which uses $(j,x)$ negatively. So at most $C|W_j|\le CqN$ edges have points listed at $j$. For $(i,x)$ there are $d_E(x)\ge c_0N-K$ edges containing $x$. The condition (1), for the $O(1)$ indices $j\in J(i,x)$, excludes at most $CqN+CK$ points, and so at most as many of these edges. At most $2pN$ of them are in $E_0$. At most $CqN$ are moved, since $x\in W_{i'}$ for the index $i'$ from which such an edge is moved, and $(i',x)$ is used by one move only. At most $(4+C_2)qN$ have been chosen before. For (3) we exclude the points which have already been listed because of $C_2qN$ edges; as at most $4qN^2$ edges are chosen in all, there are at most $4kN/C_2\le c_0N/8$ such points, if $C_2$ is large. So there is always a choice.

\emph{The exchanges.} Now take the balanced operations of $\Lis$ one after the other. Consider an operation between $i$ and $j$ in the form \eqref{eq:operation}. Its initial edges are $e_l=e(i,x_l)$ and $f_l=e(j,y_l)$. The points $x_l,y_l$ belong to $W_i\cap W_j$, and the other points of these edges are listed at $i$ and at $j$. So by (1) the $2\kappa$ edges are disjoint, and we can apply \hc X. We choose $(\mathcal O,\mathcal I)$ in the support of the distribution such that the following is avoided. Here a point is called \emph{free} if it is in an edge of $\mathcal O\cup\mathcal I$ and is not imposed.
\begin{enumerate}
\item[(i)] A free point is not in $V^i\cap V^j$, or is in $W_i\cup W_j$, or is listed at $i$ or $j$, or was a free point in an operation treated before which involves $i$ or $j$.
\item[(ii)] A free point has already been a free point of at least $\frac12\sqrt q\,N$ operations.
\item[(iii)] An edge of $\mathcal O\cup\mathcal I$ is in $E_0$, or is moved, or is an edge $e(i',x)$ or $e'(i',x)$, or was used in an operation treated before.
\end{enumerate}
We estimate the probabilities with part (c) of \hc X. At most $CqN\ell+2K$ points are excluded by (i). The total number of free points in all operations is at most $CqN^2\ell$, so that at most $C\sqrt q\,\ell N$ points are excluded by (ii). Hence (i) or (ii) occurs with probability at most $C\sqrt q\,\ell^2=o(1)$. Each point is contained in at most $C(p+\sqrt q)N$ edges which are excluded by (iii): at most $2pN$ are in $E_0$, and at most $C(1+C_2)qN$ are moved or initial; for the edges used in earlier operations, the point was free in at most $\sqrt q\,N$ operations, and it was imposed in at most $C(1+C_2)qN$. So the excluded edges which contain one of the $2k\kappa$ imposed points contribute at most $C\kappa(p+\sqrt q)N\cdot\ell/N$ to the probability of (iii), and the at most $C(p+\sqrt q)N^2$ others at most $C(p+\sqrt q)\ell$. All this is $o(1)$, because $\kappa$ and $\ell$ are at most powers of $\log N$. So there is an admissible choice.

\emph{The sets $P_i$.} Let $P_i$ consist of the edges $e(i,x)$ for $x\in W_i\setminus R_i$, including those which are moved from $i$, of the edges $e'(i,x)$ for $x\in T_i$, and, for each balanced operation between $i$ and another index as above, of the set $\mathcal I$ or $\mathcal O$ which belongs to $i$. (The set $\mathcal I$ belongs to the index $i$ in \eqref{eq:operation}, and $\mathcal O$ to $j$.) These sets are disjoint. We determine the degrees of the points in $P_i$. The free points and the points listed at $i$ are not in $W_i$. The points of an edge moved from $i$ are in $W_i$ and do not get any other edge. So a point of $W_i$ is contained only in the edges which were defined for it, and its degree is $0$ on $R_i$, $2$ on $T_i$ and $1$ on the rest of $W_i$. A free point of an operation involving $i$ is contained in one edge of $P_i$, by part (a) of \hc X and by (i). Finally let $u$ be a point listed at $i$. It was listed because of only one edge. If this is $e(i,x)$ or $e'(i,x)$, then $u$ is contained in this edge of $P_i$; in the operations with the initial edge $e(i,x)$ the other edge containing $u$ belongs to the other index. If $u$ is listed at $i$ because of an edge $e(j,x)$ with $j\ne i$, then by Theorem~\ref{thm:lists}(c) there is exactly one operation between $j$ and $i$ which uses $(j,x)$ positively, and it puts one edge containing $u$ into the class $i$. So the degree of $u$ is $1$. This proves (a). We have $|P_i|\le CqN\ell\le\sqrt q\,N$, and a point is contained in at most $C(1+C_2)qN+C\sqrt q\,N$ edges of $\bigcup_iP_i$. This proves (b).

\emph{The modification.} Let $\Delta$ be a table of defects carried by $\Gamma$, and choose a clean sublist of $\Lis$ with sum $\Delta$. For each move in this sublist, of an edge $e$ from $i$ to $j$, transfer $e$ from the class $i$ to the class $j$. For each balanced operation in it, with the notation above, exchange the sets
\[
 \{e_1,\dots,e_\kappa\}\cup\mathcal I\subset P_i\qquad\text{and}\qquad\{f_1,\dots,f_\kappa\}\cup\mathcal O\subset P_j
\]
between the two classes. Different operations of the sublist concern disjoint sets of edges: the edges of $\mathcal O\cup\mathcal I$ belong to one operation only, and an edge $e(i,x)$ is concerned only if $(i,x)$ is used positively, which happens at most once in the sublist; for an edge which is moved, only its move uses the places $(i,x)$ positively. So we can make all these changes simultaneously. Each of them changes the degrees in the classes by the negative of the operation. The sum of all changes is $-\Delta$.
\end{proof}

\section{Proof of Theorem~\ref{thm:criterion}}\label{sec:proof}

We prove the lower bound under the condition \eqref{eq:balance}. Choose the random sets such that the statements of Lemma~\ref{lem:typical} hold, and let $P_i$ be the sets of Proposition~\ref{prop:install}. All these sets are now fixed.

\subsection{The available resources}\label{ss:resources}
We delete from $\hyp_0$ the following resources, and all assignments which contain them:
\begin{itemize}
\item the edges in $E_0$ and in the sets $P_i$;
\item the pairs $(i,v)$ such that $v\in U_i\cup R_i$, or $v$ is contained in an edge of $P_i$.
\end{itemize}
Let $\hyp$ be the remaining hypergraph. By Lemma~\ref{lem:typical}(c) and Proposition~\ref{prop:install}(b) a remaining resource loses at most $CK+C(t+p+\sqrt q)N$ assignments; this is at most $\theta D$ if the constant $C_1$ in \eqref{eq:parameters} is large. So all remaining degrees are at least $(1-\theta)D-K$, and we can apply Lemma~\ref{lem:weights} with $\vartheta=2\theta$, once we have verified \eqref{eq:defects}.

Let $v\in V$ and $d=\sum_id_{P_i}(v)$. The number of remaining edges containing $v$ is $d_E(v)-d_{E_0}(v)-d$. The number of remaining pairs $(i,v)$ is
\[
 |\{i:v\in V^i\}|-\sum_i\ind_{\{v\in R_i\}}-\Bigl(d-\sum_i\ind_{\{v\in T_i\}}\Bigr),
\]
because $P_i$ covers the points of $T_i$ twice and no point of $R_i$. By \hc E and Lemma~\ref{lem:typical}(c) both numbers are equal to $d_E(v)-d-pD+O(\sqrt N\log N)$. Now let $i\in I$ and $a\le\rho$. The edges of $P_i$ cover $k_a|P_i|-|T_i\cap V_a|$ points of $V_a$. So the number of remaining pairs $(i,v)$ with $v\in V_a$ is
\[
 k_an_i-|R_i\cap V_a|-k_a|P_i|+|T_i\cap V_a|=k_a\bigl(n_i-|P_i|\bigr)-p|V_a|+O(\sqrt N\log N).
\]
After division by $k_a$ this is independent of $a$ up to $O(\sqrt N\log N)$, because $|V_a|=k_an_i+O(K)$. So \eqref{eq:defects} holds with $\xi=N^{-1/3}$, and Lemma~\ref{lem:weights} gives weights $w=(1+O(\theta))/D$ on the assignments of $\hyp$ whose margins differ from $1$ by at most $CN^{-1/3}\le N^{-1/4}$ on all remaining resources.

\subsection{The outcomes of the greedy procedure}
By \hc E there are $|E|+\sum_i|V^i|=(k+1)|E|$ resources, apart from the pairs which are not admissible, and $O(\theta N^2)$ of them have been deleted. We apply Proposition~\ref{prop:greedy} to $\hyp$ with $M=|E|$. As sets $S$ we take, among the remaining resources, for each index $i$ the set of the pairs $(i,v)$, and for each point $v$ the set of the pairs $(i,v)$, always with $m=N$. We obtain at least
\begin{equation}\label{eq:outcomes}
 \exp\bigl(|E|(\log D-k-O(\theta\log N))\bigr)
\end{equation}
matchings $\mathcal M$ of $\hyp$, with $|E|(1-O(\theta))$ edges, which leave uncovered at most $\beta N$ of the resources in each of these sets.

\subsection{Completing an outcome}\label{ss:completing}
Let $\mathcal M$ be one of these matchings. Let $N_i$ be the union of $P_i$ and of the edges $e$ with $(i,e)\in\mathcal M$. The sets $N_i$ are disjoint, their edges are subsets of $V^i$, and a point of $V^i$ has the degree $0$ in $N_i$ if it is in $R_i$, $2$ if it is in $T_i$, and $0$ or $1$ otherwise. Put
\[
 \widehat E=E\setminus\bigcup_iN_i,\qquad\widehat V^i=\{v\in V^i:d_{N_i}(v)=0\}.
\]
Then $E_0\subset\widehat E$ and $R_i\subset\widehat V^i$. The elements of $\widehat V^i\setminus R_i$ correspond to resources $(i,v)$ which are not covered by $\mathcal M$; so \eqref{eq:excess} holds. By definition
\[
 d_{N_i}(v)=1-\ind_{\{v\in\widehat V^i\}}+\ind_{\{v\in T_i\}}\qquad(v\in V^i).
\]
Summing over $i$, and using that $d_E(v)=|\{i:v\in V^i\}|$, we obtain \eqref{eq:exact}. So Proposition~\ref{prop:closing} gives a partition of $\widehat E$ into matchings $F_i$.

The sets $N_i\cup F_i$ form a partition of $E$. In the class $i$ a point $v\in V^i$ has the degree $1+\Delta_{iv}$, where
\[
 \Delta_{iv}=\ind_{\{v\in T_i\}}-\ind_{\{v\in\widehat V^i\setminus V(F_i)\}},\qquad\widehat V^i\setminus V(F_i)\subset R_i ,
\]
and a point $v\in U_i$ has the degree $0$; put $\Delta_{iv}=0$ in this case. We show that $\Delta$ is a table of defects carried by $\Gamma$. The support and the signs are right. The column sums are $0$ since $\sum_{i:v\in V^i}(1+\Delta_{iv})=d_E(v)=|\{i:v\in V^i\}|$. If the class $i$ contains $n_i+\delta_i$ edges, then
\[
 \sum_{v\in V^i\cap V_a}(1+\Delta_{iv})=k_a(n_i+\delta_i)\qquad(a\le\rho),
\]
and $|V^i\cap V_a|=k_an_i$; this gives the second equation in \eqref{eq:defect}. Finally we sum $\phi$ over the points of the edges of the class $i$. As $\phi$ has the sum $0$ on each edge, $\sum_{v\in V^i}(1+\Delta_{iv})\phi(v)=0$. By \eqref{eq:balance} we obtain $\sum_v\Delta_{iv}\phi(v)=0$. \emph{This is the only place where the condition \eqref{eq:balance} is used.}

By Proposition~\ref{prop:install}(c) the edges of $\bigcup_iP_i$ can be redistributed into sets $P'_i$ such that the degree of $v$ in the class $i$ changes by $-\Delta_{iv}$. After this modification each point of $V^i$ has the degree $1$ in the class $i$, and the points of $U_i$ have the degree $0$. So we have a partition of $E$ into matchings which cover exactly the sets $V^i$, as desired.

\subsection{The number of families}
We regard the resulting family as the set of the $|E|$ assignments $(i,e)$ such that $e$ belongs to the class $i$. The assignments of $\mathcal M$ have not been changed, so $\mathcal M$ is a subset of this set with at least $|E|(1-C\theta)$ elements. Hence a given family is obtained from at most
\[
 \sum_{l\le C\theta|E|}\binom{|E|}l\le\exp(C\theta|E|\log N)
\]
of the matchings $\mathcal M$. With \eqref{eq:outcomes} the number of families is at least $\exp(|E|(\log D-k-C\theta\log N))$. As $\theta=C_1N^{-a/26}$, this proves the lower bound in Theorem~\ref{thm:criterion}, with $c=a/27$.\qed

\section{Triples with sum zero}\label{sec:zerosum}

In this section we prove Theorem~\ref{thm:zerosum} and its consequences. Let $(W,V,E)$ be a zero-sum system with defect $K$, and let $I$ and $U_i$ be as in the theorem. We apply Theorem~\ref{thm:criterion} with $k=3$, with one part ($\rho=1$, $k_1=3$), with $H=W$ and $\phi(v)=v$, and with $D=|I|$. For fixed $x\in V$, a triple in $E$ which contains $x$ is determined by any other of its points. So two triples have at most one common point, and $d_E(x)\le\frac{n-1}2$. By (a) in Section~\ref{ss:zerosum}, for all but $O(K)$ points $y$ there is a triple in $E$ which contains $x$ and $y$.

\subsection{The first three hypotheses}
\hc E: By \eqref{eq:gaps}, $|\{i:v\in V^i\}|=|I|-|\{i:v\in U_i\}|=d_E(v)\ge D-K$, and $D=\frac n2+O(K)$. The numbers $n_i=\frac13|V\setminus U_i|$ are integers by the first condition in \eqref{eq:balance0}. Both conditions in \eqref{eq:balance0} are necessary for the existence of the $F_i$; the second one is \eqref{eq:balance}. The statement on the number of families follows, because $\log D=\log\frac n2+O(K/n)$.

\hc I: We have $\mathcal W=\R^V$. For $y\in\R^V$ let
\[
 (S_0y)_e=\frac2n\Bigl(\sum_{v\in e}y_v-\frac2n\sum_{v\in V}y_v\Bigr).
\]
For $v\in V$ let $v'\sim v$ mean that $v'\ne v$ and that $E$ contains a triple with $v$ and $v'$. Then
\[
 (\inc S_0y)_v=\frac2n\Bigl(d_E(v)y_v+\sum_{v'\sim v}y_{v'}-\frac{2d_E(v)}n\sum_{v'\in V}y_{v'}\Bigr)=y_v+O\Bigl(\frac Kn\Bigr)\norm y .
\]
So $\inc S_0$ is invertible, its inverse has norm at most $2$, and $S=S_0(\inc S_0)^{-1}$ has the required properties.

\hc L: The differences of the elements of $V$ generate $W$, since $|W\setminus V|\le K$. Let $s\in W$ be different from $0$. The translation by $s$ is a permutation of $W$ without fixed points. Each of its cycles, of length $m\ge2$, contains $\lfloor\frac m2\rfloor\ge\frac m3$ disjoint pairs $(x+s,x)$. At least $\frac n3-K$ of these pairs are in $V$.

\subsection{The exchanges}\label{ss:abelianpaths}
We verify \hc X. Let $\kappa$ pairs $(x_l,y_l)$ be given, and let $\zeta_l=x_l-y_l$; so $\zeta_l\ne0$ and $\sum_l\zeta_l=0$. Let
\[
 e_l=\{x_l,u_l,a_l\},\qquad f_l=\{y_l,v_l,d_l\}
\]
be the initial edges. The $6\kappa$ imposed points are different.

\emph{The common points.} Divide $\{1,\dots,\kappa\}$ into non-empty subsets on which the sum of the $\zeta_l$ is $0$ and which are minimal with this property. Write each of them as a cyclic sequence $(l_1,\dots,l_\sigma)$ in an arbitrary order. For each subset choose independently an element $\eta_1\in W$, uniformly at random, and let $\eta_{h+1}=\eta_h+\zeta_{l_h}$; so $\eta_{\sigma+1}=\eta_1$. Put $\lambda_{l_h}=\eta_h$ and $\mu_{l_h}=\eta_{h+1}$. Then for all $l$
\begin{equation}\label{eq:lambdamu}
 \mu_l-\lambda_l=\zeta_l,\qquad\{\lambda_1,\dots,\lambda_\kappa\}=\{\mu_1,\dots,\mu_\kappa\}.
\end{equation}
Each $\lambda_l$ is uniformly distributed on $W$. The $\lambda_l$ of one subset are different: if two of them were equal, the sum of the $\zeta$ between them would be $0$, contrary to the minimality.

\emph{The paths.} \emph{Following} $z\in W$ from $w\in W$ means going to $-z-w$; so $\{w,z,-z-w\}$ has the sum $0$. Choose $z_1,\dots,z_\kappa\in W$ uniformly at random, independently of each other and of the common points. Now omit the index $l$. We start from $u$ and follow successively
\[
 z,\ d,\ a,\ \lambda,\ \mu,\ z .
\]
This leads to the points
\[
 \begin{gathered}
 p_1=-z-u,\qquad p_2=z+u-d,\qquad p_3=-z-u+d-a,\\
 p_4=z+u-d+a-\lambda,\qquad p_5=-z-u+d-a+\lambda-\mu,
 \end{gathered}
\]
and finally to $-z-p_5=u-d+a-\lambda+\mu$. Since $u=-x-a$ and $v=-y-d$, \eqref{eq:lambdamu} gives $v-u=\zeta+a-d=\mu-\lambda+a-d$. So the last point is $v$, for every $z$, and $p_5=-z-v$. We have obtained six triples with sum $0$. Put
\[
 \{u,z,p_1\},\ \{p_2,a,p_3\},\ \{p_4,\mu,p_5\}\in\mathcal O,\qquad\{p_1,d,p_2\},\ \{p_3,\lambda,p_4\},\ \{p_5,z,v\}\in\mathcal I,
\]
for all $l$. Then $e_l$ and the triples in $\mathcal I$ for this $l$ cover $x$ and the points $u,a,d,v,z,p_1,\dots,p_5,\lambda$; and $f_l$ and those in $\mathcal O$ cover $y$ and $u,a,d,v,z,p_1,\dots,p_5,\mu$. By \eqref{eq:lambdamu}, the property (a) in \hc X holds if all the points $x,y,u,v,a,d,\lambda,z,p_1,\dots,p_5$, for all $l$, are different and belong to $V$, and if the triples belong to $E$.

\emph{Coincidences.} We show that this happens with probability $1-O(K\kappa^2/n)$. The $\lambda_l$ are uniformly distributed, and given the common points $z$ and each $p_j$ are uniformly distributed. So each of the following events has probability at most $\frac1n$, or $\frac Kn$ for the second one:
\begin{itemize}
\item one of the points $\lambda_l,z,p_j$ is equal to a given imposed point;
\item one of them is not in $V$;
\item $\lambda_l=\lambda_{l'}$, if $l$ and $l'$ are in different subsets;
\item $z$ or $p_j$ is equal to a given common point;
\item two of the points $z$, $p_j$ for different $l$ are equal.
\end{itemize}
It remains to compare the points $z,p_1,\dots,p_5$ for the same $l$. If $z$ has the same sign in two of them, their difference does not depend on $z$. These differences are
\begin{equation*}
 \begin{gathered}
 z-p_2=d-u,\qquad p_1-p_3=a-d,\qquad p_1-p_5=v-u,\qquad p_3-p_5=\mu-\lambda=\zeta,\\
 z-p_4=x+d+\lambda,\qquad p_2-p_4=\lambda-a .
 \end{gathered}
\end{equation*}
Those in the first line are not $0$, because the imposed points are different. Each of those in the second line is $0$ with probability $\frac1n$. If the signs are opposite, the two points are equal if and only if $2z=g$ for some $g\in W$ which does not depend on $z$. If $W$ has at most $K$ elements $w$ with $2w=0$, this has probability at most $\frac Kn$. In the other case $W=\F_2^m$, and the two points are equal if and only if their sum is $0$. The sums are
\begin{equation*}
 \begin{gathered}
 z+p_1=u,\quad z+p_3=x+d,\quad z+p_5=v,\quad p_1+p_2=d,\quad p_2+p_3=a,\quad p_2+p_5=u+y,\\
 p_1+p_4=a+d+\lambda,\qquad p_3+p_4=\lambda,\qquad p_4+p_5=\mu .
 \end{gathered}
\end{equation*}
The points of $V$ are different from $0$, and the imposed points are different. So the sums in the first line are not $0$. Each of those in the second line is $0$ with probability $\frac1n$.

Finally consider a triple as above with three different points in $V$. It contains an imposed point or a common point, and given this point each of its two other points is uniformly distributed. For a given point there are at most $\frac K2$ triples of different elements of $W$ with sum $0$ which contain it and are not in $E$. So the triple is not in $E$ with probability at most $\frac Kn$.

We condition on the event that all points are different and in $V$ and that all triples are in $E$. This multiplies the probabilities by at most $2$. Now (a) holds, and (b) with $|\mathcal O|=3\kappa$. A point which is not imposed can only be one of the points $\lambda_l,z,p_j$, which are uniformly distributed before the conditioning; this proves the first part of (c), and also the second part, since each triple contains one of these points. A triple without imposed points can only be $\{p_3,\lambda,p_4\}$ or $\{p_4,\mu,p_5\}$ for some $l$. The first one is determined by the pair $(\lambda,p_3)$, which is uniformly distributed on $W^2$; so it is a given triple with probability at most $6n^{-2}$. The same holds for the second one, with $(\mu,p_5)$. This proves \hc X, and hence Theorem~\ref{thm:zerosum}.\qed

\medskip
The condition (b) in the definition of a zero-sum system is used for the equations $2z=g$ only, but it is not superfluous for this proof. For instance if $W=\F_2^m\times\F_3$ and $V=W\setminus(\{0\}\times\F_3)$, and if $E$ is the set of all triples of different elements of $V$ with sum $0$, then the condition (a) holds with $K=6$, but $z=p_3$ means that $2z=x+d$, and for some $x,d$ this has $\frac n3$ solutions.

\subsection{Proof of Theorem~\ref{thm:geometries}}
For $\PG(2d-1,2)$ let $W=\F_2^{2d}$ and $V=W\setminus\{0\}$, and for $\AG(d,3)$ let $W=V=\F_3^d$. Let $E$ be the set of all triples of different elements of $V$ with sum $0$, that is, of all lines. Then $d_E(v)=\frac{N-1}2$ for all $v$. Take $|I|=\frac{N-1}2$ and $U_i=\varnothing$. In both cases $3$ divides $N$, and the sum of all elements of $W$ is $0$. So Theorem~\ref{thm:zerosum} gives the number of resolutions with classes indexed by $I$. This is $|I|!$ times the number of resolutions, and $\log|I|!=O(N\log N)$. Moreover $|E|=\frac{N(N-1)}6$ and $\log n=\log N+O(\frac1N)$.\qed

\subsection{Proof of Corollary~\ref{cor:even}}
Let $W=\F_2^{2d+1}$ and $V=W\setminus\{0\}$; so $N=2^{2d+1}-1$, and $3$ divides $N-1$. Let $D_0=\frac{N-1}2=2^{2d}-1$; this is the number of lines through each point.

\emph{Lower bound for the number of classes.} The number of points covered by a set of disjoint lines is divisible by $3$, and their sum is $0$. As the sum of all points is $0$, the points which are not covered have the sum $0$, and their number is $1$ modulo $3$. It is not $1$, since $0\notin V$. So it is at least $4$, and a partition of the lines into sets of disjoint lines has at least
\[
 \frac{N(N-1)/6}{(N-4)/3}=D_0\frac N{N-4}=D_0+2+\frac6{N-4}
\]
classes, that is, at least $D_0+3=2^{2d}+2$.

\emph{Suitable sets of gaps.} We construct subsets $U_i$ of $V$ for $D_0+3$ indices $i$, with $4$ or $7$ elements and with sum $0$, such that each point is in exactly three of them. Let $Q\subset W$ be a subspace of dimension $2$. The cosets $g+Q\ne Q$ are quadruples with sum $0$; together with the line $Q\setminus\{0\}$ they form a partition of $V$. If $g,g'$ are linearly independent modulo $Q$, the union of the cosets of $g$, $g'$ and $g+g'$ can be divided into the four lines
\[
 \{g+s,\ g'+\psi(s),\ g+g'+s+\psi(s)\}\qquad(s\in Q),
\]
where $\psi$ is the multiplication by an element of $\F_4\setminus\F_2$, if we identify $Q$ with $\F_4$; so $\psi$ and $s\mapsto s+\psi(s)$ are bijections of $Q$. Take three copies of the partition of $V$. They contain $3\cdot2^{2d-1}-3$ quadruples and $3$ lines. We replace $2^{2d-1}-5$ quadruples by lines in this way; this number is divisible by $3$. This is possible, for the following reason. In each copy choose a maximal set of disjoint lines in $W/Q=\F_2^{2d-1}$, and let $A$ be the set of the non-zero elements of $W/Q$ which are not covered. For $x\in A$ the sets $A\setminus\{x\}$ and $x+(A\setminus\{x\})$ are disjoint and do not contain $0$ and $x$; so $|A|\le2^{2d-2}$. Hence there are at least $\frac13(2^{2d-2}-1)$ disjoint lines in each copy. In all these are $2^{2d-2}-1\ge\frac13(2^{2d-1}-5)$ lines of $W/Q$, and each of them gives three cosets which can be replaced.

We obtain $D_0+3$ quadruples and $3+\frac43(2^{2d-1}-5)=\frac13(2^{2d+1}-11)$ lines, which cover each point three times. We attach to each line a quadruple which is disjoint from it, different quadruples to different lines. A line meets at most $9$ quadruples, and $\frac13(2^{2d+1}-11)+9\le2^{2d}+2$; so we can choose the quadruples one after the other. The unions of the lines and of the attached quadruples, and the remaining quadruples, are the sets $U_i$.

\emph{Conclusion.} Let $E$ be the set of all lines, and let $I$ be the set of the $D_0+3$ indices. The conditions \eqref{eq:gaps} hold with $K=7$, and $|V\setminus U_i|$ is divisible by $3$. By Theorem~\ref{thm:zerosum} there are $\exp(|E|(\log\frac N2-3+O(N^{-c})))$ partitions of the lines into classes which cover exactly the sets $V\setminus U_i$. Conversely, in every partition of the lines into $D_0+3$ sets of disjoint lines each point is missed by exactly three sets. So the argument in Section~\ref{ss:upper} gives the same upper bound for the number of all these partitions. The order of the classes changes the logarithm by $O(N\log N)$ only.\qed

\section{Steiner triple systems}\label{sec:steiner}

\subsection{The first three hypotheses}
We prove Theorem~\ref{thm:steiner} with Theorem~\ref{thm:criterion}. Let $E$ be the set of the blocks, $\rho=1$, $k=k_1=3$, $D=|I|=\frac{N-1}2$ and $U_i=\varnothing$. Then \hc E holds with $K=0$ and $n_i=\frac N3$, and \eqref{eq:balance} is the condition $\sum_{v\in V}\phi(v)=0$. Theorem~\ref{thm:criterion} counts families indexed by $I$, that is, $|I|!$ times the number of resolutions, and $\log|I|!=O(N\log N)$. For \hc I we have the exact formula
\[
 (Sy)_e=\frac1{D-1}\Bigl(\sum_{v\in e}y_v-\frac1D\sum_{v\in V}y_v\Bigr),\qquad
 (\inc Sy)_v=\frac1{D-1}\Bigl((D-1)y_v+\sum_{v'\in V}y_{v'}-\sum_{v'\in V}y_{v'}\Bigr)=y_v .
\]
Consider \hc L. By the hypothesis on $\phi$, $N=b|H|-O(K)$. If $|H|>2K$, then for each $s\in H$ there is $h$ such that $h$ and $h+s$ are labels of points; if $|H|\le2K$ then $b\ge2$, as $N$ is large, and all elements of $H$ are labels. So $H_0=H$. For $s\ne0$ consider the cycles of the translation by $s$ on $H$. In a cycle of length $m\ge2$ we choose $\lfloor\frac m2\rfloor$ disjoint pairs $(h+s,h)$, and for each of them as many disjoint pairs of points with these labels as possible, that is, at least $b-1$, and $b$ except for at most $K$ of the pairs. Altogether there are at least $cN$ disjoint pairs. The rest of this section is about \hc X.

\subsection{The chain, and the common points}
For $z\ne w$ let \emph{following} $z$ from $w$ mean going from $w$ to $z\circ w$. For fixed $z$ this is an injective map (and an involution) on $V\setminus\{z\}$; and for fixed $w$, the point $z\circ w$ is an injective function of $z$. The three points $z$, $w$, $z\circ w$ are always different.

For fixed $z$ the step \eqref{eq:chain} is an involution on the set of the pairs $(x,y)$ with $x,y\ne z$. So the chain is symmetric, and the uniform distribution is stationary. It preserves the difference
\[
 \phi(z\circ y)-\phi(z\circ x)=(-\phi(z)-\phi(y))-(-\phi(z)-\phi(x))=\phi(x)-\phi(y).
\]
For $h\in H$ let $\Omega_h$ be the set of the pairs $(x,y)$ with $x\ne y$ and $\phi(x)-\phi(y)=h$. By the hypothesis on $\phi$, and since $N$ is large, $cNb\le|\Omega_h|\le Nb$ if $\Omega_h$ is not empty. (It is empty only if $b=1$ and $h=0$.) On $\Omega_h$ the matrix of $T^m$, minus the matrix with all entries $1/|\Omega_h|$, has norm at most $(1-\eps)^m$ by assumption, and so have its entries: for $\omega,\omega'\in\Omega_h$
\begin{equation}\label{eq:mixing}
 \Bigl|\PP(\text{the chain leads from $\omega$ to $\omega'$ in $m$ steps})-\frac1{|\Omega_h|}\Bigr|\le(1-\eps)^m .
\end{equation}

Let $\kappa$ pairs $(x_l,y_l)$ and initial edges $e_l=\{x_l,u_l,a_l\}$, $f_l=\{y_l,v_l,d_l\}$ be given, with $6\kappa$ different points. Let $\zeta_l=\phi(x_l)-\phi(y_l)$. Divide $\{1,\dots,\kappa\}$ into minimal non-empty subsets on which the sum of the $\zeta_l$ is $0$, and write each of them as a cyclic sequence $(l_1,\dots,l_\sigma)$. For each of them choose independently $\eta_1\in H$ uniformly at random, let $\eta_{h+1}=\eta_h+\zeta_{l_h}$, let $\lambda_{l_h}$ be a random point with the label $\eta_h$, and let $\mu_{l_h}=\lambda_{l_{h+1}}$, where $l_{\sigma+1}=l_1$; all choices are uniform and independent. So
\begin{equation}\label{eq:lambdamu2}
 \phi(\mu_l)-\phi(\lambda_l)=\zeta_l,\qquad\{\lambda_1,\dots,\lambda_\kappa\}=\{\mu_1,\dots,\mu_\kappa\}.
\end{equation}
If $\zeta_l=0$, then $\{l\}$ is one of the subsets, and $\lambda_l=\mu_l$. The $\lambda_l$ of one subset have different labels, by the minimality, and those of different subsets are independent. If $b=1$ it is possible that no point has the label $\eta_h$; this has probability at most $K\kappa/|H|=O(\kappa/N)$, and we exclude it. Each $\lambda_l$ is equal to a given point with probability at most $\frac{2+o(1)}N$, because each label which occurs is the label of at least $\frac b2$ points. Hence with probability $1-O(\kappa^2/N)$ the common points $\lambda_1,\dots,\lambda_\kappa$ exist, are different from each other, and are not imposed points. From now on we condition on this event. Then we still have, for each point $v'$,
\begin{equation}\label{eq:lambdauniform}
 \PP(\lambda_l=v')\le\frac3N .
\end{equation}
Moreover $\lambda_l$ and $\mu_l$ are different from $u_l,v_l,a_l,d_l$.

\subsection{The paths}
Let $s$ be the smallest even integer with $s\ge\frac6\eps\log N$, and let $m=4s$. Omit the index $l$. Choose $h,h',z_1,\dots,z_m\in V$ uniformly and independently, and follow from $u$ successively
\begin{equation}\label{eq:word}
 h,\ h',\ z_1,\dots,z_m,\ a,\ d,\ \mu,\ z_1,\dots,z_m,\ \lambda,\ h',\ h .
\end{equation}
Since $m$ is even, each of the points $h,h',z_1,\dots,z_m$ occurs once at an odd and once at an even position in this sequence, $a$ and $\mu$ are at odd positions, and $d$ and $\lambda$ at even ones. Let
\[
 u'=h\circ u,\quad U=h'\circ u',\qquad v'=h\circ v,\quad\overline V=h'\circ v',\quad\overline W=\lambda\circ\overline V,
\]
and for $w\in V$ let $w_1=a\circ w$, $w_2=d\circ w_1$ and $w_3=\mu\circ w_2$. We say that the path \emph{closes at $w$} if all these steps are defined, if $U\ne w_3$, and if following $z_1,\dots,z_m$ leads from $U$ to $w$ and also from $w_3$ to $\overline W$. Then the path from $u$ leads through $u',U,w,w_1,w_2,w_3,\overline W,\overline V,v'$ to $v$. As $m$ is even, the condition on $z_1,\dots,z_m$ means that the chain \eqref{eq:chain}, driven by $z_1,\dots,z_m$, leads from $(U,w_3)$ to $(w,\overline W)$.

\emph{These two pairs are in the same set $\Omega_{\boldsymbol\cdot}$.} Indeed $\phi(w_3)=-\phi(\mu)+\phi(d)-\phi(a)-\phi(w)$ and $\phi(\overline W)=-\phi(\lambda)-\phi(\overline V)$, and
\[
 \phi(U)-\phi(\overline V)=\phi(u)-\phi(v)=\bigl(-\phi(x)-\phi(a)\bigr)-\bigl(-\phi(y)-\phi(d)\bigr)=-\zeta-\phi(a)+\phi(d).
\]
With \eqref{eq:lambdamu2} this gives $\phi(U)-\phi(w_3)=\phi(w)-\phi(\overline W)$.

Now $z_\nu$ is uniform on $V$, and a step of the chain from $(x,y)$ is defined if and only if $z_\nu\ne x,y$. So for given $h,h',\lambda,\mu$ and $w$ the path closes at $w$ with probability $(1-\frac2N)^m(\frac1{|\Omega|}+O(N^{-24}))$, where $\Omega$ is the set which contains the two pairs, unless one of the steps is not defined or one of the pairs has two equal elements; this concerns $O(1)$ points $w$ only. The path closes at one point $w$ at most. So, if $u',U,v',\overline V,\overline W$ are defined, the path closes with probability at least $c/b$.

\emph{The distribution.} First we choose the common points. Given them, we choose for each $l$ independently a path as above, conditioned on the event that it closes. Finally we condition on the event that there are no unwanted coincidences between points; this is made precise in Section~\ref{ss:different}. Let $\mathcal O$ be the set of the blocks used in the steps at odd positions, for all $l$, and $\mathcal I$ the set of those at even positions.

\subsection{Cutting the paths}
Let $g\in\{0,s,2s,3s\}$. We compare a path which closes with the following \emph{cut experiment}, for given $\lambda$ and $\mu$. Choose $h,h'$ and $w\in V$ uniformly and independently, and $z_\nu$ for $\nu\le g$ and for $\nu>g+s$. Let the chain run from $(U,w_3)$ for $g$ steps, and backwards from $(w,\overline W)$ for $m-g-s$ steps. So we know its positions at the times $\nu\le g$ and $\nu\ge g+s$; we call these times, and the $z_\nu$ which have been chosen, \emph{visible}. Let $\PP_g$ be the probability in this experiment. Let $\mathcal B$ be an event which depends only on the data of the cut experiment, and which includes that all steps in it are defined. Then
\begin{equation}\label{eq:cut}
 \PP(\mathcal B\mid\text{the path closes})\le C\,\PP_g(\mathcal B).
\end{equation}
Indeed, for given data the chain is led from its position at the time $g$ to that at the time $g+s$ by $z_{g+1},\dots,z_{g+s}$ with probability at most $\frac1{|\Omega|}+N^{-6}\le\frac C{Nb}$. In the cut experiment $w$ is uniform; so summing over $w$ gives a factor $N$. Finally we divide by the probability that the path closes, which is at least $c/b$ also after averaging over $h$ and $h'$, because the steps $u',U,v',\overline V,\overline W$ are defined with probability $1-O(\frac1N)$.

\subsection{The points are different}\label{ss:different}
Let $X_\nu$ be the point which is reached from $U$ after following $z_1,\dots,z_\nu$, and $Y_\nu$ the point which is reached from $w_3$ in the same way. So $X_0=U$, $Y_0=w_3$, $X_m=w$, $Y_m=\overline W$, and the position of the chain at the time $\nu$ is $(X_\nu,Y_\nu)$ if $\nu$ is even, and $(Y_\nu,X_\nu)$ if $\nu$ is odd. We show that the following points on a path are different, with probability $1-O(m^2/N)$:
\begin{equation}\label{eq:points}
 u,v,a,d,\lambda,\mu,\quad h,h',z_1,\dots,z_m,\quad u',v',\overline V,\quad w_1,w_2,\quad X_0,\dots,X_m,\ Y_0,\dots,Y_m .
\end{equation}
(If $\zeta=0$, then $\lambda=\mu$ by definition; this is not a coincidence in the sense of the following discussion.) There are $O(m^2)$ pairs. For each pair we choose $g$ such that both points are visible in the cut experiment; this is possible because the four open intervals $(g,g+s)$, and also the four sets $\{g+1,\dots,g+s\}$, are disjoint, and only two times have to be avoided. By \eqref{eq:cut} it is sufficient to show that the two points coincide with probability $O(\frac1N)$ in the cut experiment, \emph{on average over the common points}. We go through the cases.

\begin{enumerate}
\item \emph{A pair in one block.} The points which are used in one step are different. This concerns the triples $\{u,h,u'\}$, $\{u',h',U\}$, $\{v,h,v'\}$, $\{v',h',\overline V\}$, $\{\overline V,\lambda,\overline W\}$, $\{w,a,w_1\}$, $\{w_1,d,w_2\}$, $\{w_2,\mu,w_3\}$, $\{X_{\nu-1},z_\nu,X_\nu\}$ and $\{Y_{\nu-1},z_\nu,Y_\nu\}$.
\item \emph{Pairs which are different by construction.} As $u\ne v$, we have $u'\ne v'$ and $U\ne\overline V$. As $a\ne d$, we have $w\ne w_2$, since $w=a\circ w_1$ and $w_2=d\circ w_1$. As $d\ne\mu$, we have $w_1\ne w_3$. Finally $X_\nu\ne Y_\nu$ for all $\nu$.
\item \emph{One of the points is $u,v,a,d,\lambda$ or $\mu$.} These points are given. Each other point is an injective function of a uniform variable, if the other variables are fixed: of itself for $h,h',z_\nu$; of $h$ for $u',v'$; of $h'$ for $U,\overline V,\overline W$; of $w$ for $w,w_1,w_2,w_3$; and $X_\nu,Y_\nu$ are injective functions of $z_\nu$ if $1\le\nu\le g$, and of $z_{\nu+1}$ if $g+s\le\nu<m$. So the probability is at most $\frac1N$.
\item \emph{Two of the points $h,h',u',U,v',\overline V,\overline W$.} After (1) and (2) there remain: $h$ with $h'$; $h$ with $U,\overline V,\overline W$; $u'$ with $\overline V,\overline W$; $v'$ with $U,\overline W$; and $h'$ with $\overline W$, $U$ with $\overline W$. In all cases except for the last two, fix $h$; then one of the two points is fixed and the other one is an injective function of $h'$. If $h'=\overline W=\lambda\circ\overline V$, then the block of $h'$ and $\lambda$ is that of $h'$ and $v'$, so $\overline V=h'\circ\lambda=h'\circ v'$ and $v'=\lambda$; this has probability at most $\frac1N$ because of $h$. If $U=\overline W=\lambda\circ\overline V$, then $\lambda=U\circ\overline V$. Here neither $h$ nor $h'$ is sufficient. But in the cut experiment $U$ and $\overline V$ do not depend on $\lambda$, so on average over $\lambda$ this has probability at most $\frac3N$ by \eqref{eq:lambdauniform}.
\item \emph{Two of the points $w,w_1,w_2,w_3$.} After (1) and (2) there remains $w=w_3=\mu\circ w_2$, that is, $\mu=w\circ w_2$. Since $w$ and $w_2$ do not depend on $\mu$, this has probability at most $\frac3N$ on average over $\mu$.
\item \emph{One of $w,w_1,w_2,w_3$ and one of $h,h',z_\nu,u',U,v',\overline V,\overline W$.} The second point does not depend on $w$, and the first one is an injective function of $w$.
\item \emph{One of the points $z_\nu$, and one of $h,h',u',U,v',\overline V,\overline W$ or $z_{\nu'}$ with $\nu'\ne\nu$.} The second point does not depend on $z_\nu$.
\item \emph{One of the points is $X_\nu$ or $Y_\nu$ with $1\le\nu\le g$.} Suppose that the other point is not $X_{\nu'}$ or $Y_{\nu'}$ with $\nu<\nu'\le g$; otherwise we exchange the two points. Then it is $z_\nu$, or $X_\nu$ or $Y_\nu$, and we are in the case (1) or (2); or it does not depend on $z_\nu$, and then the first point is an injective function of $z_\nu$, if all other variables are fixed.
\item \emph{One of the points is $X_\nu$ or $Y_\nu$ with $g+s\le\nu<m$, the other one is not as in} (8). This is the same with $z_{\nu+1}$ instead of $z_\nu$, and with the opposite order.
\end{enumerate}
So the points \eqref{eq:points} are different, apart from an event of probability $O(m^2/N)$ on average over the common points. Moreover, by (3) and \eqref{eq:cut}, each point of a path which is not imposed or common is equal to a given point with probability at most $\frac CN$, for given common points. The paths for different $l$ are independent given the common points. Hence with probability $1-O(\kappa^2m^2/N)=1-o(1)$ there is no coincidence between points of different paths either, nor between a point of a path and an imposed or common point which does not belong to it; here the points $x_l$ and $y_l$ are included. We condition on this event.

\subsection{Proof of the properties in \texorpdfstring{\hc X}{(X)}}
\emph{Part} (a). The edges $e_l$ and the blocks at even positions cover the points $x_l,u_l,a_l$, then all inside points of the paths, $v_l$, and the points which are followed at even positions, that is, $d_l$, $\lambda_l$, $h$, $h'$ and all $z_\nu$. The $f_l$ and the blocks at odd positions cover $y_l,v_l,d_l$, the inside points of the paths, $u_l$, and $a_l$, $\mu_l$, $h$, $h'$ and all $z_\nu$. All these points are different, and the sets of the $\lambda_l$ and of the $\mu_l$ are equal. This proves (a). In particular no block is used twice.

\emph{Part} (b). There are $\kappa(2m+8)$ blocks in all, and this is at most $(\log N)^3$ for $N\ge N_0(\eps)$. In (c) below the factors which depend on $\eps$ are absorbed in the same way, with $\ell=(\log N)^3$.

\emph{Part} (c). The last conditioning multiplies the probabilities by at most $2$. As we have seen, a given point is equal to a given one of the $O(\kappa m)$ points of the paths, which is not imposed, with probability at most $\frac CN$; for the common points this is \eqref{eq:lambdauniform}. This gives the first statement, and also the second one, since each block of a path contains a point which is not imposed. Now let $B$ be a given block which contains no imposed point. We consider the blocks of a path which do not contain $u,v,a$ or $d$, in a cut experiment in which they are visible.
\begin{itemize}
\item The blocks $\{u',h',U\}$ and $\{v',h',\overline V\}$: here $u'$ and $v'$ are injective functions of $h$, which is independent of $h'$. So each of these blocks is equal to $B$ with probability at most $C/N^2$.
\item The blocks $\{X_{\nu-1},z_\nu,X_\nu\}$ and $\{Y_{\nu-1},z_\nu,Y_\nu\}$ with $\nu\le g$: the point $X_{\nu-1}$ is an injective function of $z_{\nu-1}$, or of $h'$ if $\nu=1$, and $Y_{\nu-1}$ of $z_{\nu-1}$, or of $w$ if $\nu=1$; these variables are independent of $z_\nu$. So we have the same bound. For $\nu>g+s$ we use $X_\nu$, $Y_\nu$ and $z_{\nu+1}$, or $w$ and $h'$ if $\nu=m$.
\item The block $\{w_2,\mu,w_3\}$: by \eqref{eq:lambdauniform} we have $\mu\in B$ with probability at most $\frac9N$, and for given $\mu$ the point $w_2$, an injective function of $w$, is in $B$ with probability at most $\frac3N$. In the same way for $\{\overline V,\lambda,\overline W\}$, with $\overline V$ and $h'$.
\end{itemize}
There are $O(\kappa m)$ blocks. This proves (c), and hence \hc X and Theorem~\ref{thm:steiner}.\qed

\subsection{An infinite family}\label{ss:family}
Now we prove Corollary~\ref{cor:netto}. Let $p\equiv7\pmod{12}$ be a prime. As $6$ divides $p-1$, there is $\omega\in\F_p$ of order $6$; then $\omega^2-\omega+1=0$. Let $\chi$ be the quadratic character of $\F_p$, with $\chi(0)=0$. We have $\chi(-1)=-1$ since $p\equiv3\pmod4$.

\emph{The Netto system.} The map $x\mapsto(\omega-1)x+1$ permutes $0,1,\omega$ cyclically, and $\omega-1=\omega^2$ is a square. So the group of the maps $x\mapsto sx+t$, $s$ a non-zero square, $t\in\F_p$, which has $\frac12p(p-1)$ elements, leads to at most $\frac16p(p-1)$ blocks. For $x\ne z$ exactly one of $x-z$ and $z-x$ is a square. If $x-z$ is a square, the map $w\mapsto(x-z)w+z$ sends $0,1,\omega$ to $z$, $x$, $z+\omega(x-z)$; if $z-x$ is a square, we obtain in the same way $x$, $z$ and $x+\omega(z-x)=z+(1-\omega)(x-z)$, and $1-\omega=\omega^{-1}$. So each pair of points is in at least one block, and by counting in exactly one, and the third point is
\begin{equation}\label{eq:nettothird}
 z+\omega^{\chi(x-z)}(x-z).
\end{equation}
This is the description of the Netto systems given in \cite{DGMOS}, where it is attributed to Delandtsheer, Doyen, Siemons and Tamburini. Since two points of $V=\F_p\times\F_3$ with different second coordinates are in exactly one block of the first kind in \eqref{eq:netto}, \eqref{eq:netto} is a Steiner triple system of order $N=3p$; we have $N\equiv3\pmod6$. The map $\phi(x,i)=i$ has the sum $0$ on all blocks, and $\sum_{v\in V}\phi(v)=p(0+1+2)=0$. The hypothesis on the labels holds with $b=p$ and $K=0$. So the corollary follows from Theorem~\ref{thm:steiner} and the following proposition.

\begin{proposition}\label{prop:gap}
If $p$ is large, the operator $T$ of the system \eqref{eq:netto} has norm at most $1-\frac1{500}$ on the orthogonal complement of the functions of $\phi(x)-\phi(y)$.
\end{proposition}

\begin{lemma}\label{lem:twooperators}
Let $P$ and $S$ be self-adjoint operators of norm at most $1$ on a Euclidean space, let $\mathcal G$ be a subspace, and let $0\le\rho_0,\sigma_0<1$ be such that $Pg=g$ for $g\in\mathcal G$, $|\langle Pf,f\rangle|\le\rho_0\norm f_2^2$ for $f\perp\mathcal G$, and $|\langle Sg,g\rangle|\le\sigma_0\norm g_2^2$ for $g\in\mathcal G$. For $0<\vartheta<1$ the norm of $\vartheta P+(1-\vartheta)S$ is at most
\[
 1-\min\Bigl(\frac{\vartheta(1-\rho_0)(1-\sigma_0)^2}{36},\ \frac{(1-\vartheta)(1-\sigma_0)}2\Bigr).
\]
\end{lemma}
\begin{proof}
The norm of a self-adjoint operator is the maximum of the absolute value of its quadratic form on unit vectors. Let $F=g+f$ be a unit vector with $g\in\mathcal G$ and $f\perp\mathcal G$. As $P$ preserves the orthogonal complement of $\mathcal G$, $|\langle PF,F\rangle|\le1-(1-\rho_0)\norm f_2^2$. And $|\langle SF,F\rangle|\le\sigma_0+2\norm f_2+\norm f_2^2\le\sigma_0+3\norm f_2$. If $\norm f_2\ge\frac16(1-\sigma_0)$, use the first estimate for $P$ and $|\langle SF,F\rangle|\le1$; otherwise $|\langle SF,F\rangle|\le\frac12(1+\sigma_0)$, and $|\langle PF,F\rangle|\le1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
We write the points as $(\alpha,i)$ with $\alpha\in\F_p$, $i\in\F_3$. Following $(\gamma,k)$ from $(\alpha,i)$ leads to $(-\alpha-\gamma,-i-k)$ if $k\ne i$, and within the fibre $\F_p\times\{i\}$ if $k=i$. The operator $T$ preserves the functions on each set $\Omega_h$, $h\in\F_3$. We show that on the space of the functions with mean $0$ on $\Omega_h$ its norm is at most $1-\frac1{500}$. In both cases below we write $T=\vartheta P+(1-\vartheta)S$, by distinguishing two sets of points $z$. The set to which $z$ belongs is the same for a step and for the reversed step, so $P$ and $S$ are symmetric Markov operators. We use the norm $\norm\cdot_2$ for the uniform distribution on $\Omega_h$.

\emph{First case: $h\ne0$.} Let $((\alpha,i),(\alpha',i'))\in\Omega_h$, so $i'=i-h\ne i$, and let $z=(\gamma,k)$. Let $P$ correspond to the $p$ points $z$ with $k\ne i,i'$, and $S$ to the $2(p-1)$ others; so $\vartheta=\frac p{3p-2}\ge\frac13$. If $k\ne i,i'$, then $k=-i-i'$, and the step leads to the pair of $(-\alpha'-\gamma,i)$ and $(-\alpha-\gamma,i')$. Here $\gamma$ is uniform, and the difference of the first coordinates is $\alpha-\alpha'$ as before. So $P$ is the orthogonal projection onto the space of the functions of $(\alpha-\alpha',i)$. Let $\mathcal G$ be the space of those functions of $(\alpha-\alpha',i)$ which have mean $0$. Then $\rho_0=0$. Now let $k=i$. The step leads to the pair of $(-\alpha'-\gamma,i+h)$, because $-i'-i=-2i+h=i+h$, and of $(\alpha'',i)$, where $\alpha''=\gamma+\omega^{\chi(\alpha-\gamma)}(\alpha-\gamma)$ by \eqref{eq:nettothird}. Consider this for fixed $\alpha-\alpha'$ and $\alpha-\gamma\ne0$, and uniform $\alpha$. The difference $-\alpha'-\gamma-\alpha''$ is $-3\alpha$ plus a term which is fixed, so it is uniform on $\F_p$. In the same way for $k=i'$; there the new first index is $i'=i-h$. Hence for $g\in\mathcal G$, the orthogonal projection of $Sg$ to $\mathcal G$ is the function
\[
 \tfrac12\bigl(\bar g(i+h)+\bar g(i-h)\bigr)=-\tfrac12\bar g(i),
\]
where $\bar g(i)$ is the mean of $g(\cdot,i)$, and $\sum_i\bar g(i)=0$. So $\sigma_0=\frac12$. Lemma~\ref{lem:twooperators} gives the bound $1-\frac1{432}$.

\emph{Second case: $h=0$.} Now $\Omega_0$ consists of the pairs $((\alpha,i),(\alpha',i))$ with $\alpha\ne\alpha'$. Let $P$ correspond to the $2p$ points $z=(\gamma,k)$ with $k\ne i$, and $S$ to the $p-2$ points in the fibre of $i$; so $\vartheta=\frac{2p}{3p-2}\ge\frac23$. A step of the first kind leads to the pair of $(-\alpha'-\gamma,i'')$ and $(-\alpha-\gamma,i'')$, where $i''=-i-k$ is one of the two indices different from $i$, with probability $\frac12$ each. The difference $\delta=\alpha-\alpha'$ is preserved, and $\gamma$ is uniform. So if $\bar F(\delta,i)$ denotes the mean of $F$ over the pairs in the fibre of $i$ with difference $\delta$, then $PF=\frac12\sum_{i''\ne i}\bar F(\delta,i'')$. This operator is the identity on the functions of $\delta$, it is $-\frac12$ on the functions of $(\delta,i)$ with $\sum_i\bar F(\delta,i)=0$ for all $\delta$, and $0$ on the orthogonal complement of the functions of $(\delta,i)$. Let $\mathcal G$ be the space of the functions of $\delta$ with mean $0$. So $\rho_0=\frac12$. We claim that $S$ satisfies the hypothesis of the lemma with $\sigma_0=\frac12+O(p^{-1/2})$. This gives the bound $1-\frac23\cdot\frac12\cdot\frac{0.49^2}{36}\le1-\frac1{500}$ for large $p$.

\emph{Proof of the claim.} Consider a step with $z=(\gamma,i)$, and let $\beta=\alpha-\gamma$; so $\beta\ne0$ and $\beta\ne\delta$, since $\alpha'-\gamma=\beta-\delta$. By \eqref{eq:nettothird} the new difference is
\begin{equation}\label{eq:newdifference}
 \delta'=\omega^{\chi(\beta-\delta)}(\beta-\delta)-\omega^{\chi(\beta)}\beta .
\end{equation}
It depends only on $\delta$ and $\beta$. So for $g\in\mathcal G$ we have $Sg=Mg$, where $Mg(\delta)=\frac1{p-2}\sum_{\beta\ne0,\delta}g(\delta')$. We estimate the norm of $M$ on the functions on $\F_p^*$ with mean $0$. Write $M=M_1+M_2$, where $M_1$ is the part of the sum with $\chi(\beta)=\chi(\beta-\delta)$ and $M_2$ the part with $\chi(\beta)=-\chi(\beta-\delta)$.

If $\chi(\beta)=\chi(\beta-\delta)=\epsilon$, then $\delta'=-\omega^\epsilon\delta$. The number of such $\beta$ is
\[
 \sum_{\beta\ne0,\delta}\frac{(1+\epsilon\chi(\beta))(1+\epsilon\chi(\beta-\delta))}4=\frac{p-3}4 ,
\]
because the sums of $\chi(\beta)$, $\chi(\beta-\delta)$ and $\chi(\beta)\chi(\beta-\delta)$ over $\beta\ne0,\delta$ are $-\chi(\delta)$, $-\chi(-\delta)=\chi(\delta)$ and $-1$. So $M_1g(\delta)=\frac{p-3}{4(p-2)}(g(-\omega\delta)+g(-\omega^{-1}\delta))$, and $M_1$ has norm at most $\frac12$.

If $\chi(\beta-\delta)=\epsilon=-\chi(\beta)$, then $\delta'=(\omega^\epsilon-\omega^{-\epsilon})\beta-\omega^\epsilon\delta$. As $\omega^2\ne1$, this is a polynomial of degree $1$ in $\beta$, and its zero $\omega^\epsilon\delta/(\omega^\epsilon-\omega^{-\epsilon})$ is different from $0$ and from $\delta$. Let $\psi\ne1$ be a multiplicative character of $\F_p$, with $\psi(0)=0$. Then
\[
 M_2\psi(\delta)=\frac1{p-2}\sum_{\epsilon=\pm1}\ \sum_{\beta\ne0,\delta}\frac{(1+\epsilon\chi(\beta-\delta))(1-\epsilon\chi(\beta))}4\,\psi\bigl((\omega^\epsilon-\omega^{-\epsilon})\beta-\omega^\epsilon\delta\bigr).
\]
Expanding the product, we obtain eight sums over $\beta$ of products of characters of polynomials of degree $1$ with different zeros, and the factor $\psi(\cdot)$ is not trivial. By Weil's bound \cite{Weil} each of them is at most $2\sqrt p+2$ in absolute value. So $|M_2\psi(\delta)|\le Cp^{-1/2}$ for all $\delta$. Now $M_2$ commutes with the maps $g(\delta)\mapsto g(s\delta)$ for all non-zero squares $s$, by \eqref{eq:newdifference}. So it preserves the spaces spanned by $\psi$ and $\psi\chi$, where $\psi$ runs over the characters; these spaces are orthogonal to each other for different pairs $\{\psi,\psi\chi\}$. Let $g=\sum_\psi\hat g(\psi)\psi$ have mean $0$, that is, $\hat g(1)=0$. The component of $M_2g$ in the space spanned by $\psi$ and $\psi\chi$ is $\hat g(\psi)M_2\psi+\hat g(\psi\chi)M_2(\psi\chi)$, whose norm is at most $Cp^{-1/2}(|\hat g(\psi)|^2+|\hat g(\psi\chi)|^2)^{1/2}$. Summing the squares gives $\norm{M_2g}_2\le Cp^{-1/2}\norm g_2$. This proves the claim.
\end{proof}

We have also computed the norms numerically for small $p$. For $p=7,19,31,43,67,79$ the norm of $T$ on the functions with mean $0$ on $\Omega_0$ is $0.79$, $0.85$, $0.86$, $0.87$, $0.87$ and $0.85$, and for $\Omega_h$ with $h\ne0$ it decreases from $0.49$ to $0.35$. \programsplace

\section{Remarks}\label{sec:remarks}

\subsection{The criterion of Hou and Zhang}\label{ss:HZ}
In \cite[Theorems~2.2 and~2.3]{HZ} a regular uniform hypergraph is considered whose vertices are divided into a bounded number of parts, such that all edges have the same number of points in each part. The condition (H4) there requires that for any two different points $x,y$ of the same part there are many pairs $(R,B)$ of matchings with $d_R-d_B=\ind_{\{x\}}-\ind_{\{y\}}$. Suppose that $\phi$ is a map to an abelian group which has the sum $0$ on all edges. Summing over the edges of $R$ and of $B$ gives
\[
 0-0=\sum_v(d_R(v)-d_B(v))\phi(v)=\phi(x)-\phi(y).
\]
For $\PG(2d-1,2)$ and $\AG(d,3)$ we can take for $\phi$ the inclusion into $\F_2^{2d}$ or the identity, which is injective. So there is no such pair $(R,B)$ for any $x\ne y$. It does not help to choose the parts differently: each part contains points of every edge, so there are at most three parts, and one of them contains two points. The same argument applies if one replaces the lines by larger edges which are unions of disjoint lines. For the systems \eqref{eq:netto} the condition fails for points in different fibres, if there is only one part. And there cannot be more parts: if every block had exactly one point in a part with at least two points, a block containing two of these points would be a contradiction, and if there were a part with a single point, all blocks would contain this point. So the results of this paper do not follow directly from those of \cite{HZ}. But the architecture of our proof is that of \cite{HZ}, and before of \cite{BM}. For almost all Steiner triple systems the result is that of \cite{HZ}, and we do not give a new proof, because we have not verified the spectral condition for them.

\subsection{Group tables}
Let $G$ be a finite group of order $n$, and let $\pi$ be the projection to its abelianization $H$, written additively. Consider the triples $(x,y,xy)$ in the disjoint union of three copies $A,B,C$ of $G$. Then $k=\rho=3$, all $k_a$ are $1$, and $\phi$ is $\pi$ on $A$ and $B$ and $-\pi$ on $C$. The hypotheses \hc E, \hc I and \hc L are easily verified, with $V_1=A$. The hypothesis \hc X is \cite[Lemma~7.1]{V} if all pairs are in $A\cup B$; if a bounded number of cells for each row, column and symbol is missing in $E$, one conditions on the event that they are not used. If they are in $A\cup C$, replace the table by the table of the products $x^{-1}(xy)=y$. So Theorem~\ref{thm:criterion} contains the result of \cite{V} on group tables, and the proof of the last step in Section~\ref{sec:closing} is simpler than the one given there.

\subsection{What is not covered}
The hypotheses of Theorem~\ref{thm:criterion} are restrictive in two ways.

\emph{Mixing.} It is not sufficient to assume that the group of labels is small. Let $S_0$ be a fixed Steiner triple system, and consider its direct powers $S_0^d$: the points are the sequences of length $d$ of points of $S_0$, and in each coordinate the points of a block form a block of $S_0$ or are equal. The chain \eqref{eq:chain} preserves the set of the coordinates in which $x$ and $y$ are equal. So there is no spectral gap in the sense of Theorem~\ref{thm:steiner}, unless this set is determined by the labels, as in $\AG(d,3)$. We do not know whether these systems have many resolutions, if $S_0$ has no labels and $N\equiv3\pmod6$.

\emph{The size of the group of labels.} For the lines of $\PG(n-1,3)$, which have four points, every quadratic form $f$ on $\F_3^n$ is a labelling: it is well defined on the points, and $f(u)+f(v)+f(u+v)+f(u-v)=3(f(u)+f(v))=0$. So the universal group of labels has at least $3^{n(n+1)/2}$ elements, more than any power of the number $N$ of points. The hypothesis \hc L does not hold for it, and our method does not apply.

For Steiner triple systems the possible groups of labels are related to the ranks of the incidence matrix over $\F_2$ and $\F_3$, which were studied by Doyen, Hubaut and Vandensavel \cite{DHV}.

\subsection{Questions}
It would be natural to replace the hypotheses \hc I and \hc X by a single one: that the chain on pairs of points mixes in $O(\log N)$ steps on the pairs with a given difference of labels. For Steiner triple systems whose labels are equidistributed Theorem~\ref{thm:steiner} does this. It would also be interesting to have a more precise estimate for $\PG(2d-1,2)$ and $\AG(d,3)$, or a proof for smaller $N$. The number of resolutions of $\AG(3,3)$, a system with only $27$ points, is not known to us; there are $17\,641$ partitions of the points into lines, and more than $10^7$ resolutions.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. Most tools of Sections~\ref{sec:counting}, \ref{sec:lists}, \ref{sec:installation} and~\ref{ss:abelianpaths} come from \cite{V}, and go back to notes written with Astra~6.3. The moves of whole edges (Section~\ref{ss:moves}), the greedy last step (Section~\ref{sec:closing}), the extension to systems with a single set of points, the criterion, the results on Steiner triple systems, the text and the programs are the work of Claude (Anthropic; the model Opus~5.6, used through Claude Code). The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The formal proof was written and audited by separate AI agents (Claude Opus~5.6 and Sonnet~5.6); the audit compared the formal statements with this text. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{DGM{\etalchar{+}}16}

\bibitem[Bak76]{Baker}
Ronald~D. Baker.
\newblock Partitioning the planes of {$\mathrm{AG}_{2m}(2)$} into 2-designs.
\newblock {\em Discrete Math.}, 15(3):205--211, 1976.
\newblock \href {https://doi.org/10.1016/0012-365X(76)90025-X}
  {\path{doi:10.1016/0012-365X(76)90025-X}}.

\bibitem[BCF26]{BCF}
Qian Bao, Yaojun Chen, and Liangdong Fan.
\newblock Resolvability of random {Steiner} triple systems, 2026.
\newblock Preprint, version 1, 18 December 2026.
\newblock \href {https://arxiv.org/abs/2612.30939} {\path{arXiv:2612.30939}}.

\bibitem[BDS20]{BDS}
Simona Boyadzhiyska, Shagnik Das, and Tibor Szab{\'o}.
\newblock Enumerating extensions of mutually orthogonal {Latin} squares.
\newblock {\em Des. Codes Cryptogr.}, 88(10):2187--2206, 2020.
\newblock \href {https://arxiv.org/abs/1910.02753} {\path{arXiv:1910.02753}},
  \href {https://doi.org/10.1007/s10623-020-00771-6}
  {\path{doi:10.1007/s10623-020-00771-6}}.

\bibitem[BM25]{BM}
Candida Bowtell and Richard Montgomery.
\newblock Almost every {Latin} square has a decomposition into transversals,
  2025.
\newblock \href {https://arxiv.org/abs/2501.05438} {\path{arXiv:2501.05438}}.

\bibitem[DDK25]{DDK}
Tantan Dai, Alexander Divoux, and Tom Kelly.
\newblock Entropy bounds for perfect matchings in bipartite hypergraphs, 2025.
\newblock Version 2, 20 May 2026.
\newblock \href {https://arxiv.org/abs/2506.17652} {\path{arXiv:2506.17652}}.

\bibitem[DGM{\etalchar{+}}16]{DGMOS}
Diane~M. Donovan, Terry~S. Griggs, Thomas~A. McCourt, Jakub Opr{\v s}al, and
  David Stanovsk{\'y}.
\newblock Distributive and anti-distributive {Mendelsohn} triple systems.
\newblock {\em Canad. Math. Bull.}, 59(1):36--49, 2016.
\newblock \href {https://arxiv.org/abs/1411.5194} {\path{arXiv:1411.5194}},
  \href {https://doi.org/10.4153/CMB-2015-053-2}
  {\path{doi:10.4153/CMB-2015-053-2}}.

\bibitem[DHV78]{DHV}
Jean Doyen, Xavier Hubaut, and Monique Vandensavel.
\newblock Ranks of incidence matrices of {Steiner} triple systems.
\newblock {\em Math. Z.}, 163(3):251--259, 1978.
\newblock \href {https://doi.org/10.1007/BF01174898}
  {\path{doi:10.1007/BF01174898}}.

\bibitem[EMM23]{EMMq}
Sean Eberhard, Freddie Manners, and Rudi Mrazovi{\'c}.
\newblock Transversals in quasirandom {Latin} squares.
\newblock {\em Proc. Lond. Math. Soc.}, 127(1):84--115, 2023.
\newblock \href {https://arxiv.org/abs/2209.02180} {\path{arXiv:2209.02180}},
  \href {https://doi.org/10.1112/plms.12538} {\path{doi:10.1112/plms.12538}}.

\bibitem[FK20]{FK}
Asaf Ferber and Matthew Kwan.
\newblock Almost all {Steiner} triple systems are almost resolvable.
\newblock {\em Forum Math. Sigma}, 8:e39, 2020.
\newblock \href {https://arxiv.org/abs/1907.06744} {\path{arXiv:1907.06744}},
  \href {https://doi.org/10.1017/fms.2020.29} {\path{doi:10.1017/fms.2020.29}}.

\bibitem[HT25]{HT}
Philipp Heering and Vladislav Taranchuk.
\newblock Line-parallelisms of {$\mathrm{PG}(n,2)$} from {Preparata}-like
  codes, 2025.
\newblock \href {https://arxiv.org/abs/2508.19901} {\path{arXiv:2508.19901}}.

\bibitem[HZ26]{HZ}
Jianfeng Hou and Yixiao Zhang.
\newblock Resolutions of random designs and regular hypergraphs, 2026.
\newblock Preprint, version 1, 21 December 2026.
\newblock \href {https://arxiv.org/abs/2612.35504} {\path{arXiv:2612.35504}}.

\bibitem[Kee18]{KeevashII}
Peter Keevash.
\newblock The existence of designs {II}, 2018.
\newblock \href {https://arxiv.org/abs/1802.05900} {\path{arXiv:1802.05900}}.

\bibitem[Kwa20]{Kwan}
Matthew Kwan.
\newblock Almost all {Steiner} triple systems have perfect matchings.
\newblock {\em Proc. Lond. Math. Soc.}, 121(6):1468--1495, 2020.
\newblock \href {https://arxiv.org/abs/1611.02246} {\path{arXiv:1611.02246}},
  \href {https://doi.org/10.1112/plms.12373} {\path{doi:10.1112/plms.12373}}.

\bibitem[Mes13]{Meszka}
Mariusz Meszka.
\newblock The chromatic index of projective triple systems.
\newblock {\em J. Combin. Des.}, 21(11):531--540, 2013.
\newblock \href {https://doi.org/10.1002/jcd.21368}
  {\path{doi:10.1002/jcd.21368}}.

\bibitem[SXK20]{SXK}
Minjia Shi, Li~Xu, and Denis~S. Krotov.
\newblock On the number of resolvable {Steiner} triple systems of small 3-rank.
\newblock {\em Des. Codes Cryptogr.}, 88(6):1037--1046, 2020.
\newblock \href {https://arxiv.org/abs/1907.00266} {\path{arXiv:1907.00266}},
  \href {https://doi.org/10.1007/s10623-020-00725-y}
  {\path{doi:10.1007/s10623-020-00725-y}}.

\bibitem[TZ26]{TZ}
Yantao Tang and Yi~Zhao.
\newblock Counting near-spanning matchings in {Latin} squares and {Steiner}
  triple systems, 2026.
\newblock \href {https://arxiv.org/abs/2609.11006} {\path{arXiv:2609.11006}}.

\bibitem[Vin26]{V}
Emma Vine.
\newblock Decompositions of group tables into transversals, and their chromatic
  number, 2026.
\newblock Preprint, not peer reviewed; \companiondoi.

\bibitem[Wei48]{Weil}
Andr{\'e} Weil.
\newblock On some exponential sums.
\newblock {\em Proc. Natl. Acad. Sci. USA}, 34(5):204--207, 1948.
\newblock \href {https://doi.org/10.1073/pnas.34.5.204}
  {\path{doi:10.1073/pnas.34.5.204}}.

\bibitem[XF22]{XF}
Lei Xu and Tao Feng.
\newblock The chromatic index of finite projective spaces, 2022.
\newblock Version 2, 25 June 2023.
\newblock \href {https://arxiv.org/abs/2206.00900} {\path{arXiv:2206.00900}}.

\bibitem[ZZS73]{ZZS}
G.~V. Zaitsev, V.~A. Zinoviev, and N.~V. Semakov.
\newblock Interrelation of {Preparata} and {Hamming} codes and extension of
  {Hamming} codes to new double-error-correcting codes.
\newblock In {\em Proceedings of the 2nd International Symposium on Information
  Theory}, pages 257--263, 1973.

\end{thebibliography}

\end{document}